\documentclass[a4paper,UKenglish,cleveref,autoref,thm-restate]{lipics-v2021}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc,shapes.misc,patterns,decorations.pathreplacing}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{listings}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}

\definecolor{proved}{RGB}{38,110,74}
\definecolor{trusted}{RGB}{178,94,30}
\definecolor{untrusted}{RGB}{110,110,110}
\definecolor{accent}{RGB}{31,84,140}
\definecolor{soft}{RGB}{232,240,248}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=accent}

\lstdefinestyle{hol}{basicstyle=\ttfamily\small,columns=fullflexible,keepspaces=true,
  frame=none,xleftmargin=1em,showstringspaces=false,escapeinside={(*@}{@*)}}
\newcommand{\holtrace}{HOLTrace}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\id}[1]{\texttt{\detokenize{#1}}}
\newcommand{\repo}{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46}
\newcommand{\src}[2]{\href{\repo/#1\#L#2}{\nolinkurl{#1}:#2}}
\newcommand{\file}[1]{\href{\repo/#1}{\nolinkurl{#1}}}
\newcommand{\effortrepo}{https://github.com/JUrban/verified-holtrace/blob/aa53c4e32be014639aae547dd1aa7fee75be278d}
\newcommand{\efile}[1]{\href{\effortrepo/#1}{\nolinkurl{#1}}}
\newcommand{\goalsrepo}{https://github.com/JUrban/verified-holtrace/blob/9c0e7bbf3fa548d8397988b877d1c7dc9bb1d3cb}
\newcommand{\gfile}[1]{\href{\goalsrepo/#1}{\nolinkurl{#1}}}
\newcommand{\glink}[3]{\href{\goalsrepo/#1\#L#2}{\id{#3}}}
\newcommand{\hlink}[3]{\href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/#1\#L#2}{\id{#3}}}
\newcommand{\hol}[2]{\href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/#1\#L#2}{HOL Light's \nolinkurl{#1}:#2}}
\newcommand{\sbn}[2]{\href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/#1\#L#2}{s2n-bignum's \nolinkurl{#1}:#2}}

\title{Fermat's Last Theorem in Thirty Seconds: A Verified x86-64 Checker for HOL Light Proofs}
\titlerunning{Fermat's Last Theorem in Thirty Seconds}

\author{Josef Urban}{AI4REASON, Czechia \and University of Gothenburg and Chalmers University of Technology, Gothenburg, Sweden}{}{}{}
\authorrunning{J. Urban}

\Copyright{Josef Urban}

\ccsdesc[500]{Theory of computation~Logic and verification}
\ccsdesc[300]{Software and its engineering~Formal software verification}

\keywords{proof checking, HOL Light, machine-code verification, x86-64, s2n-bignum, Fermat's Last Theorem, proof compression}

\supplement{Checker, proofs, measurements and the published certificate}
\supplementdetails[subcategory={Source code and data}]{Software}{https://github.com/JUrban/verified-holtrace}

\funding{This work was supported by the ERC Advanced Grant NextReason (grant agreement 101200949) and by the sponsors of the AI4REASON institute (\url{https://ai4reason.eu/funding}).}

\hideLIPIcs

\relatedversion{This extended version adds a companion guide to the formalization (\cref{app:guide}), a longer discussion of why fast checking matters and what a certificate costs to produce (\cref{app:why}), the details of the checker's check of its own proof (\cref{app:self}), an account of what it took to build the checker (\cref{app:effort}), and a later interface that checks a proof against a separate file of goals (\cref{app:goals}).}

\begin{document}

\maketitle

\begin{abstract}
A formal proof of Fermat's Last Theorem now exists in HOL Light and another in Lean. Rechecking either of them with its own system takes hours. We present a proof checker for HOL Light proof traces that is written directly in x86-64 machine code and whose correctness is proved in HOL Light with Harrison's s2n-bignum framework. The theorem covers every possible input file: if the checker returns success, the requested statement is derivable from the three axioms of higher-order logic and the definitions it depends on, which the caller fixes in advance. The checker always returns, and no compiler is trusted. Because nothing in the proof file is trusted, the proof can be rewritten freely. We shortened the HOL Light proof of Fermat's Last Theorem from 109.6 to 52.6 million steps, mostly by reproving an expensive class-number calculation and by learning reusable lemmas. On one core of a 2017 server processor our checker verifies the shortened proof in 29.9 seconds, against 68.7 seconds for Bernstein's unverified C checker on the same file and with the same memory set-up. On a 2024 laptop, an independent rerun took 15.0 seconds, against 35.3 seconds for the C checker. Anyone can download the 548\,MB certificate and repeat the check in a few minutes without installing HOL Light.
\end{abstract}

\section{Introduction}
\label{sec:intro}

In 2026 Fermat's Last Theorem (FLT) was formalized twice, independently: once in HOL Light~\cite{fermathol} and once in Lean~\cite{fermatlean}. These are among the largest formal proofs ever written. The HOL Light development loads 4.67 million lines of proof scripts and takes about four hours on one core. The Lean development is about 13 million lines, and rechecking its proofs with the Lean kernel took almost fifteen hours on one core. Both figures are their projects' own, measured on their machines.

Why recheck at all? A proof assistant contains a lot of code: parsers, tactics, decision procedures, and, increasingly, AI systems that write the proof scripts. Following the LCF tradition~\cite{gordon1979lcf}, HOL Light funnels every theorem through a small \emph{kernel}, so only the kernel has to be trusted. Barendregt and Wiedijk call this the de~Bruijn criterion: a proof should be checkable by a small, independent program~\cite{barendregt2005}. Pollack asked the same question more directly: how should one believe a machine-checked proof~\cite{pollack1998}? The cleanest answer is to export every primitive step to a file and give that file to a separate checker that knows nothing about how the proof was found.

That moves the trust to the checker. If the checker has a bug, it could accept a false proof. The natural fix is to verify the checker itself, and several projects have done that for higher-order logic~\cite{kumar2016,abrahamsson2020,candle2022}. So far this has usually come at a price in speed. On the same exported FLT trace, the Candle kernel took about an hour, while Bernstein's unverified C checker needed about four minutes, although the two did somewhat different work (\cref{sec:background}).

Why should checking be fast, when producing the trace takes hours? Recording the HOL Light proof of FLT took the Fermat authors about eight hours, twice the ordinary load~\cite{fermathol}. But a proof is produced once and checked many times, and the number of checks keeps growing: readers, every build that depends on the result, and above all machines. In AI proof search and reinforcement learning the checker sits in the inner loop and supplies the reward, and a learner will exploit any gap it finds, so the checker should be both fast and verified. Large AI-written developments, such as the 13-million-line Lean proof of FLT, will not be read line by line, so a cheap check that can be trusted becomes the gate. Proofs about machine code are large as well: building the HOL Light proof of our own checker makes about 460 million calls to the primitive inference rules. If such proofs can be checked in seconds, code can ship with a proof that its user checks before running it, as in proof-carrying code~\cite{necula1997}, and every build can be verified, not just one release. Cheap checks also make it routine to run several independent checkers on the same file, and keep old proofs easy to recheck after the systems that produced them have changed. \Cref{app:why} discusses these reasons at more length, together with the cost of producing a certificate.

This paper shows that the price of verification in speed can be negative. Our contributions are:
\begin{itemize}
\item A checker for Bernstein's \holtrace{} format~\cite{holtrace}, written in 26,621 bytes of x86-64 code and data, with a HOL Light proof, built on the s2n-bignum x86 model~\cite{s2nbignum}, that the code is correct for every input (\cref{sec:theorem,sec:proof}). If it returns 1, the requested goal is derivable with no hypotheses. It always returns. The proof is about the bytes that run, so no compiler is trusted.
\item A way to say exactly which theorem is being checked. A \emph{task}, fixed independently of the proof file, gives the goal, the permitted axioms and the definitions the goal depends on. For FLT this pins down 26 declarations, so a proof cannot quietly give \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L48}{\code{+}} or \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L218}{\code{EXP}} a different meaning.\footnote{Names in blue link to their sources: HOL Light's library, the Fermat development, or, for the checker's own definitions and theorems, our repository at revision \href{https://github.com/JUrban/verified-holtrace/tree/c51d02a5ff7450970011f755d38aeca809b6ab46}{\code{c51d02a}}. \Cref{app:guide} gives the file and line of each.}
\item A shortened FLT certificate. Since nothing in the file is trusted, it can be transformed freely. We reduced the HOL Light proof from 109,639,392 to 52,629,113 claims (\cref{sec:shortening}), checked from scratch by both our checker and the C checker.
\item Measurements (\cref{sec:evaluation}). On one core, with the file in the operating system's cache, our checker takes 29.89\,s on the shortened proof, while the C checker takes 68.65\,s on the same file with the same memory set-up. On a 2024 laptop the same comparison gives 14.98\,s against 35.27\,s. The certificate and a short recipe for rechecking it are public.
\end{itemize}

\Cref{fig:overview} shows how the pieces fit together. For readers who want to explore the proof files, \cref{app:guide} is a companion guide to the formalization, with links to the definitions and theorems that carry the meaning.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,minimum height=10mm,inner sep=2pt},
  ut/.style={box,fill=gray!10,draw=untrusted},
  pr/.style={box,fill=proved!12,draw=proved,thick},
  tr/.style={box,fill=trusted!10,draw=trusted},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[ut,text width=24mm] (scripts) at (0,0) {HOL Light\\proof scripts\\4.67M lines};
\node[ut,text width=24mm] (trace) at (3.1,0) {exported kernel trace\\207.5M claims};
\node[ut,text width=24mm] (short) at (6.2,0) {pruning and\\shortening tools};
\node[ut,text width=24mm] (cert) at (9.3,0) {certificate\\52.6M claims\\2\,GB};
\node[pr,text width=28mm] (checker) at (9.3,-2.0) {verified\\x86-64 checker\\26,621 bytes};
\node[tr,text width=28mm] (task) at (5.4,-2.0) {task:\\FLT statement,\\3 axioms, 26 pins};
\node[box,text width=9mm] (verdict) at (11.9,-2.0) {0 or 1};
\node[tr,text width=80mm,minimum height=7mm] (trust) at (7.35,-3.45) {trusted: HOL Light kernel, s2n-bignum x86 model,\\launcher, operating system, processor};
\draw[arr] (scripts) -- (trace);
\draw[arr] (trace) -- (short);
\draw[arr] (short) -- (cert);
\draw[arr] (cert) -- (checker);
\draw[arr] (task) -- (checker);
\draw[arr] (checker) -- (verdict);
\draw[densely dashed,proved,thick] (checker.south) -- (checker.south|-trust.north);
\begin{scope}[on background layer]
\node[draw=untrusted,dashed,rounded corners,fit=(scripts)(trace)(short)(cert),inner sep=5pt,label={[font=\scriptsize,text=untrusted]above:untrusted: anything here may be wrong}] {};
\end{scope}
\end{tikzpicture}
\caption{The setting. Everything in the grey dashed box can be wrong without affecting soundness: the proof scripts, the tactics, the exporter, and every tool that later rewrote the proof. The checker reads the certificate from its first byte, and the task is specified separately. Green marks the component whose machine code is proved correct; orange marks what that proof relies on.}
\label{fig:overview}
\end{figure}

\subparagraph*{How this work was done.} Most of the engineering and proof work was carried out by generative AI systems under the author's direction, and this paper was drafted with AI assistance; the disclosure before the references gives the details. The soundness claims do not rest on trusting those systems: they rest on proofs that HOL Light replays from scratch. The author reran the published check independently on his own laptop (\cref{sec:evaluation}), and everything else reported here is backed by artifacts in the public repository~\cite{repo}: proofs that replay in HOL Light, raw timing data, and scripts that regenerate every table.

\section{Background}
\label{sec:background}

\subsection{Fermat's Last Theorem and its formal proofs}

FLT states that for every integer $n \geq 3$ there are no positive integers $x, y, z$ with $x^n + y^n = z^n$. Wiles proved it in 1995, completing an argument that runs through elliptic curves and modular forms~\cite{wiles1995,taylorwiles1995}. A counterexample with a prime exponent $p \geq 5$ would give a \emph{Frey curve}, an elliptic curve with very unusual properties. That curve would have to be modular, and level lowering would then produce a cusp form of weight 2 on $\Gamma_0(2)$. No such form exists.

A Lean formalization of this argument was started by Buzzard and collaborators in 2024~\cite{buzzardflt}, building on a complete formalization of the regular-prime case~\cite{fltregular}. In 2026 two complete formal proofs appeared. The Lean one~\cite{fermatlean} was written by an AI system in eleven days and has about 13 million lines. The HOL Light one~\cite{fermathol}, which we check here, loads 3,014 files with 4.67 million lines. It follows the same chain of steps but differs in many details. For example, it obtains the exponents 5, 7, 11 and 13 from Kummer's theorem for regular primes, and establishes regularity through class-number-one results for the corresponding cyclotomic fields. The one for $\mathbb{Q}(\zeta_{13})$ will reappear in \cref{sec:shortening} as by far the most expensive single theorem in the trace.

\subsection{LCF kernels and proof traces}

HOL Light is a proof assistant for classical higher-order logic, the simply typed $\lambda$-calculus with a type of truth values~\cite{harrison1996hol}. Its kernel provides ten inference rules (\cref{tab:rules}), two ways to make definitions (constants, and new types carved out of existing ones by a predicate), and three axioms: extensionality, choice and infinity. Everything else is built on top. A theorem is a \emph{sequent} $\Gamma \vdash p$, a conclusion $p$ with a finite set of hypotheses $\Gamma$.

\begin{table}[t]
\caption{The ten primitive rules of HOL Light, with the one-letter record names used by \holtrace. Hypotheses are omitted. DEDUCT\_ANTISYM also removes $q$ from the hypotheses of $p$ and vice versa.}
\label{tab:rules}
\centering\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{\quad}lll@{}}
\toprule
\code{R} & REFL & $\vdash t = t$ & \code{U} & ASSUME & $p \vdash p$ \\
\code{B} & BETA & $\vdash (\lambda x.\,t)\,x = t$ & \code{V} & TRANS & from $s=t$, $t=u$: $s=u$ \\
\code{E} & MK\_COMB & from $f=g$, $x=y$: $f\,x = g\,y$ & \code{F} & ABS & from $s=t$: $\lambda x.\,s = \lambda x.\,t$ \\
\code{P} & EQ\_MP & from $p=q$ and $p$: $q$ & \code{Z} & DEDUCT\_ANTISYM & from $p$, $q$: $p=q$ \\
\code{S} & INST & substitute terms & \code{T} & INST\_TYPE & substitute types \\
\bottomrule
\end{tabular}
\end{table}

Exporting HOL Light proofs step by step has a history. OpenTheory defines a portable article format for HOL proofs~\cite{hurd2011}, and Kaliszyk and Krauss recorded whole HOL Light developments, Flyspeck included, as compact traces in which every type, term and theorem is referred to by number; after offline preprocessing, their import into Isabelle/HOL ran faster than HOL Light processes the same developments~\cite{kaliszyk2013}. Bernstein's \holtrace{} tools~\cite{holtrace} record every kernel step of a HOL Light session in a compact text format, and include an unverified C checker, \href{https://holtrace.cr.yp.to/}{\code{holtrace-verify}}, and a pruner that keeps only the steps a chosen theorem depends on. The Fermat project used them to export its whole proof: 20 segments, 6.4\,GB, 207.5 million claims. We joined the segments into a single file, resolving the 122,200 cross-segment imports to the earlier proofs, and pruned it to the 109.6 million claims that FLT needs.

\subsection{How long does checking take today?}

\Cref{tab:landscape} collects the times we know of. They measure different amounts of work, so they cannot be compared directly, but they give a sense of scale. For example, on the 20 segments the C checker accepted each segment's imports as axioms, while Candle checked all 122,200 of them against earlier exports. They were also measured on different machines. The HOL Light load time is the Fermat authors' figure~\cite{fermathol}, and the Lean figures come from the Lean FLT repository~\cite{fermatlean}. The other rows are ours, run on a 2017 server that was shared with other jobs (\cref{sec:evaluation}). The machine matters: for the HOL Light replay of the same 20 segments, the Fermat authors report 4\,h\,24\,min of CPU time~\cite{fermattrace}, about a quarter of our 17.1\,h. Carneiro reports that Lean4Lean, a Lean kernel written in Lean, runs 20--50\% slower than the reference C++ kernel on Mathlib~\cite{lean4lean}.

\begin{table}[t]
\caption{Published and measured times for checking or building a complete formal proof of FLT. Rows without a thread count are single-threaded. Rows marked $^\ast$ are other groups' measurements on their own machines; the others are ours, on the shared 2017 server described in \cref{sec:evaluation}. Our checker's results are in \cref{sec:evaluation}.}
\label{tab:landscape}
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llr@{}}
\toprule
System and task & What is processed & Time \\
\midrule
HOL Light, loading the proof scripts$^\ast$ & 4.67M lines of scripts & about 4\,h \\
HOL Light kernel, replaying the trace$^\ast$ & 20 segments, 207.5M claims & 4.4\,h CPU \\
HOL Light kernel, replaying the trace & same 20 segments & 17.1\,h CPU \\
Candle, replaying the trace & same 20 segments & 1.0\,h \\
Bernstein's C checker & same 20 segments & 238\,s \\
Bernstein's C checker & joined and pruned, 109.6M claims & 137\,s \\
\midrule
Lean, \code{lake build} (96 parallel jobs)$^\ast$ & about 13M lines & 5.5\,h \\
Lean kernel replay via \code{comparator}$^\ast$ & same proof & 14.8\,h \\
nanoda, a separate Lean kernel (16 threads)$^\ast$ & 1.05M declarations, 37.8\,GB export & about 30\,min \\
\bottomrule
\end{tabular}
\end{table}

\section{The trace format by example}
\label{sec:format}

\Cref{fig:trace} shows a complete \holtrace{} proof of $p = p$. Each line is a record. Records that introduce types, terms and theorems append to three separate tables, and later records refer back to earlier entries by distance: \code{!} means the most recent entry, \code{@} the one before, \code{\#} the one before that. The file is 68 bytes long. To read the record \code{e\#!@}, for example, look up the type three back in the type table (\code{bool}), then the newest and the second newest terms ($(=)\,p$ and $p$), and form the application $(=)\,p\,p$, which is $p = p$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  rec/.style={font=\ttfamily\footnotesize,anchor=west,inner sep=1pt},
  ent/.style={draw,rounded corners=1.5pt,font=\footnotesize,anchor=west,minimum height=4.2mm,inner sep=2pt,fill=white},
  ty/.style={ent,draw=accent,fill=soft},
  tm/.style={ent,draw=proved,fill=proved!8},
  th/.style={ent,draw=trusted,fill=trusted!10},
  mk/.style={-{Stealth[length=1.6mm]},gray!70},
  lbl/.style={font=\scriptsize,text=gray!80!black,above,inner sep=1pt}]
\def\dy{0.5}
\node[rec] (h)  at (0,0) {HOLTrace 1};
\node[rec] (l1) at (0,-1*\dy) {b0bool};
\node[rec] (l2) at (0,-2*\dy) {b2!!fun};
\node[rec] (l3) at (0,-3*\dy) {b2@!fun};
\node[rec] (l4) at (0,-4*\dy) {c!=};
\node[rec] (l5) at (0,-5*\dy) {d\#p};
\node[rec] (l6) at (0,-6*\dy) {e@@!};
\node[rec] (l7) at (0,-7*\dy) {e\#!@};
\node[rec] (l8) at (0,-8*\dy) {R\#};
\node[rec] (l9) at (0,-9*\dy) {t!};
\node[rec] (l10) at (0,-10*\dy) {/!EXAMPLE};
\node[font=\scriptsize\bfseries,text=accent] at (5.4,0) {types};
\node[font=\scriptsize\bfseries,text=proved] at (8.5,0) {terms};
\node[font=\scriptsize\bfseries,text=trusted] at (11.6,0) {theorems};
\node[ty] (T0) at (4.6,-1*\dy) {T0: \texttt{bool}};
\node[ty] (T1) at (4.6,-2*\dy) {T1: \texttt{bool->bool}};
\node[ty] (T2) at (4.6,-3*\dy) {T2: \texttt{bool->bool->bool}};
\node[tm] (M0) at (7.6,-4*\dy) {M0: \texttt{=} at T2};
\node[tm] (M1) at (7.6,-5*\dy) {M1: variable $p$};
\node[tm] (M2) at (7.6,-6*\dy) {M2: $(=)\;p$};
\node[tm] (M3) at (7.6,-7*\dy) {M3: $p = p$};
\node[th,draw=trusted,dashed] (P) at (10.5,-8*\dy) {pending: REFL M1};
\node[th] (H0) at (10.5,-9*\dy) {H0: $\vdash p = p$};
\node[font=\scriptsize,anchor=west] at (10.5,-10*\dy) {named \texttt{EXAMPLE}};
\draw[mk] (l1.east) -- node[lbl]{} (T0.west);
\draw[mk] (l2.east) -- node[lbl,pos=0.45]{fun of T0, T0} (T1.west);
\draw[mk] (l3.east) -- node[lbl,pos=0.45]{fun of T0, T1} (T2.west);
\draw[mk] (l4.east) -- node[lbl,pos=0.35]{constant at T2} (M0.west);
\draw[mk] (l5.east) -- node[lbl,pos=0.35]{variable of type T0} (M1.west);
\draw[mk] (l6.east) -- node[lbl,pos=0.35]{type T1; apply M0 to M1} (M2.west);
\draw[mk] (l7.east) -- node[lbl,pos=0.35]{type T0; apply M2 to M1} (M3.west);
\draw[mk] (l8.east) -- node[lbl,pos=0.3]{rule R on M1} (P.west);
\draw[mk] (l9.east) -- node[lbl,pos=0.42]{claim M3; must equal the pending result} (H0.west);
\draw[mk] (l10.east) -- ([xshift=-1pt]10.5,-10*\dy);
\end{tikzpicture}
\caption{A complete 68-byte \holtrace{} proof of $p = p$ and the tables it builds. Each record refers back by distance within its own table: \texttt{!} is the newest entry, \texttt{@} the one before, \texttt{\#} the one before that. The claim on \texttt{t!} enters the theorem table only after it has been compared with the result of the pending rule. Our checker rejects this file when asked to check FLT, and would still reject it if the name were \texttt{FERMAT\_LAST\_THEOREM}.}
\label{fig:trace}
\end{figure}

The FLT certificate has the same shape, with 52.6 million claims and about 114 million term records. The point of the format is that every step is tiny and local. There is no search: a checker only has to decode references, build terms, apply one rule at a time, and compare.

\section{What exactly is proved}
\label{sec:theorem}

\subsection{Tasks: saying which theorem you mean}

A checker that only reports ``the last claim is a theorem'' is not enough. The file could define \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L218}{\code{EXP}} as a function that always returns 0, prove the resulting trivial statement, and name it \href{https://github.com/hol-light-family/Fermat/blob/65219203458bc475f762099ebee7ca2dec060843/FLT/fermat_last_theorem.ml\#L62}{\code{FERMAT\_LAST\_THEOREM}}. To rule this out, the caller supplies a \emph{task}: a closed Boolean goal, the permitted axiom statements, and a list of required declarations. For FLT the goal is

\begin{lstlisting}
!(n:num) (x:num) (y:num) (z:num).
  3 <= n /\ ~(x = 0) /\ ~(y = 0) /\ ~(z = 0)
  ==> ~(x EXP n + y EXP n = z EXP n)
\end{lstlisting}

\noindent and the task requires 26 declarations: the 22 constant definitions underneath the statement (such as those of \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L48}{\code{+}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L218}{\code{EXP}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L273}{\code{<=}}), the types \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/pair.ml\#L55}{\code{prod}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L61}{\code{num}}, and the two predicates \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L22}{\code{ONE\_ONE}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L25}{\code{ONTO}} that appear in the axiom of infinity. Every other definition and type definition in the file is checked as it is read, using HOL's usual rules, which make definitions conservative. To introduce a new type, for instance, the file must first prove that the defining predicate has a witness. \Cref{app:goals} describes a way to state goals of one's own choice in a second \holtrace{} file, from which the task is built.

\subsection{The main theorem}

The main result, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\code{HT\_START\_TASK\_MACHINE}}\footnote{Stated at \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\nolinkurl{proof/startup_machine.ml}, line 14}; the proof of the generic theorem it builds on, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml\#L128}{\code{HT\_TASK\_MACHINE}}, is at \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml\#L128}{\nolinkurl{proof/typed_assembly.ml}, line 128}.}, is stated in terms of the s2n-bignum model of x86-64. With memory and register parameters abbreviated, it reads:

\begin{lstlisting}
!job bs ...
  ht_start_layout job ... bs ...
  ==> hoare x86 (ht_start_entry job ... bs ...)
       (\s. ht_drive_return ... (read RAX s) s /\
            (read RAX s = word 0 \/
             read RAX s = word 1 /\
             ?ds. ht_task_check job (MAP val bs) = SOME ds /\
                  ht_task_result job (MAP ht_translate ds)))
\end{lstlisting}

In words: for every task \code{job} and every list of input bytes \code{bs}, if the code, data and task are laid out in memory as agreed (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L6}{\code{ht\_start\_layout}}), then execution from the entry point \emph{eventually} reaches a state where the checker has returned properly to its caller with 0 or 1 in register \code{RAX}. If it returned 1, a functional reference checker, written as an ordinary HOL function, accepts the same bytes with a history \code{ds}, and that history, translated into a typed formulation of HOL, derives the goal from the permitted axioms with no hypotheses.

Three consequences are worth spelling out. First, the theorem quantifies over \emph{all} inputs, including truncated, corrupted or adversarial files. Second, s2n-bignum's \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1210}{\code{hoare}} is defined through an inductive \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1070}{\code{eventually}} predicate: either the postcondition holds, or a next step exists and every possible next state eventually satisfies it. This rules out getting stuck and running forever, so the theorem also gives termination, though no time bound. Third, returning 0 promises nothing. The checker has finite tables and a bound on one internal search, and it accepts only a restricted profile of the format. A valid proof can therefore be rejected. The guarantee is one-sided by design.

\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L29}{\code{HT\_START\_MACHINE}} instantiates the task to FLT. The same machine code also has corollaries for two library theorems, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/int.ml\#L2623}{\code{ONE\_OR\_PRIME}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Multivariate/cauchy.ml\#L25947}{\code{JORDAN\_SCHOENFLIES\_S2}}.

\subsection{What remains trusted}

The proof was checked by HOL Light, so we trust its kernel and the OCaml system that runs it. The s2n-bignum model has to describe the processor correctly for the instructions the checker uses. We list the 101 instruction forms that occur and compared the model with the real processor in 158 sampled cases using s2n-bignum's own testing tools. That is evidence, not proof. Finally, a short C launcher maps the input file, allocates memory, sets up the task and reports the result. It is not covered by the theorem, and neither are the operating system and the hardware. Nothing in the certificate is trusted: not its statement, its definitions, any hints, or the tools that produced or rewrote it.

\section{How the proof is organised}
\label{sec:proof}

\Cref{fig:layers} shows the structure. Each arrow is a HOL Light theorem.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  lay/.style={draw=proved,fill=proved!8,rounded corners=2pt,text width=44mm,align=center,font=\small,minimum height=9mm},
  arr/.style={-{Stealth[length=2mm]},thick,proved},
  lab/.style={font=\scriptsize,align=left,text width=52mm,anchor=west}]
\node[lay] (a) at (0,0) {x86-64 bytes of the checker};
\node[lay] (b) at (0,-1.35) {machine states in the s2n-bignum model};
\node[lay] (c) at (0,-2.7) {functional reference checker};
\node[lay] (d) at (0,-4.05) {derivation in typed HOL};
\node[lay,draw=accent,fill=soft] (e) at (0,-5.4) {truth in every model; FLT over HOL Light's \code{num}};
\draw[arr] (a) -- (b); \draw[arr] (b) -- (c); \draw[arr] (c) -- (d); \draw[arr,accent] (d) -- (e);
\node[lab] at (2.7,-0.67) {symbolic execution of each instruction, record handler by record handler};
\node[lab] at (2.7,-2.02) {an invariant relates memory, registers and tables to the reference state after each record};
\node[lab] at (2.7,-3.37) {soundness of each rule and definition check; translation of the internal type encoding};
\node[lab] at (2.7,-4.72) {optional: needs an explicit assumption about a universe of sets (\cref{sec:meaning})};
\end{tikzpicture}
\caption{The layers of the correctness proof, from the bytes that run to the logic. The first three arrows give \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\code{HT\_START\_TASK\_MACHINE}}. The last one gives the semantic corollaries.}
\label{fig:layers}
\end{figure}

\subparagraph*{A reference checker in logic.} We first wrote the checker as a HOL function from byte lists to an optional history. It reads records in order, keeps tables of types and terms, an archive of proved claims and a pending inference, and checks definitions against the theory built so far. Its soundness theorem says that every accepted history consists of genuine derivations in a direct typed calculus with explicit type applications. Internally the specification encodes type operators in a slightly different way, and a separate translation proof recovers the typing in the direct calculus.

\subparagraph*{Machine code that follows it.} The assembly program also reads one record at a time, dispatching to a handler for each record kind. For each handler, a theorem states that if memory currently \emph{represents} the reference state, then after the handler runs it represents the state after that record, or the program has returned 0. These theorems are proved by s2n-bignum's symbolic execution: HOL Light steps through the actual instructions and keeps track of registers, flags and memory as formulas. A driver theorem then chains the handlers together by induction on the remaining input.

To give a flavour of what the handlers check, take \code{E}, application congruence. Given $\Gamma \vdash f = g$ and $\Delta \vdash x = y$, the file may claim $\Gamma \cup \Delta \vdash f\,x = g\,y$. The machine has to decode the two premise references, check that the types fit, match both applications against the claim, and check both inclusions between the claimed hypotheses and $\Gamma \cup \Delta$. Checking only that every claimed hypothesis is justified would let a file silently drop a hypothesis it needs; checking both directions prevents that. Only after all of this does the claim enter the archive.

\subparagraph*{Start-up and identity.} A separate theorem covers the 125-byte initializer, and the proof compares, byte for byte, the image it talks about with the section in the executable. The proved image has 26,621 bytes: 515 bytes of data, the initializer, and a 25,981-byte checker body. A clean replay of the whole machine-code proof, from an empty HOL Light session, took about 45 minutes on our host. \Cref{app:guide} follows these layers through the proof files.

\section{Making a verified checker fast}
\label{sec:fast}

Most of the time in a \holtrace{} check goes into terms, not logic. A rule like \code{E} is trivial; the work is in building, sharing and comparing the terms it talks about. Writing the checker directly in assembly let us choose data layouts freely. The proof obligation was the same in every case: each shortcut must be justified by an invariant, and when in doubt the checker may reject.

\subparagraph*{Storing each term once.} Terms are interned in hash tables so that equal terms get the same internal number, and most comparisons become integer comparisons. Each bucket of the table carries a small bitmap summarising which keys might be in its chain (\cref{fig:intern}). A clear bit proves absence, and since most lookups during a check are for new terms, most chain walks are skipped. Correctness never depends on the hash function: on a possible hit the full keys are compared. Compound terms are bucketed by their larger child, which keeps related entries close in memory.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,
  cell/.style={draw,minimum height=6mm,anchor=west,inner sep=2pt},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[cell,minimum width=26mm,fill=soft] (head) at (0,0) {chain head};
\node[cell,minimum width=34mm,fill=proved!10,right=0pt of head] (bits) {\footnotesize summary bits 0010\,0100\,\ldots};
\node[above=1mm of head.north west,anchor=south west,font=\scriptsize] {one bucket};
\node[cell,minimum width=22mm] (n1) at (0.6,-1.4) {key $k_1$, next};
\node[cell,minimum width=22mm,right=8mm of n1] (n2) {key $k_2$, next};
\node[cell,minimum width=10mm,right=8mm of n2] (n3) {$\bot$};
\draw[arr] (head.south) -- ++(0,-0.45) -| (n1.north);
\draw[arr] (n1) -- (n2); \draw[arr] (n2) -- (n3);
\node[anchor=west,align=left,text width=56mm,font=\footnotesize] at (6.9,-0.45) {lookup of key $k$:\\1.\ test the summary bit chosen by $k$\\2.\ clear: $k$ is absent, insert it\\3.\ set: walk the chain, comparing full keys};
\end{tikzpicture}
\caption{A bucket of the term dictionary. The summary bit can only show that a key is \emph{absent}, so a wrong bit could only cost time, never accept a wrong term.}
\label{fig:intern}
\end{figure}

\subparagraph*{Names for output, positions for comparison.} HOL terms are equal up to renaming of bound variables: $\lambda x.\,x$ and $\lambda y.\,y$ are the same function. The checker keeps the names from the file, because the final comparison with the goal is exact. Alongside, it builds \emph{locally nameless} comparison forms~\cite{chargueraud2012,debruijn1972}, in which a bound variable is replaced by its distance to its binder and a free variable keeps its identity (\cref{fig:nameless}). A proved lemma states that two terms have the same comparison form exactly when they are alpha-equivalent. With these forms, the checker compares hypothesis sets up to renaming and checks substitutions without having to guess the fresh names the producer chose.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,level distance=8mm,
  every node/.style={inner sep=1.5pt},
  level 1/.style={sibling distance=14mm},level 2/.style={sibling distance=10mm}]
\node at (-0.2,0.55) {named: $\lambda x.\,f\,x\,y$};
\node (r1) at (0,0) {$\lambda x$} child {node {$@$} child {node {$@$} child {node {$f$}} child {node[text=accent] {$x$}}} child {node {$y$}}};
\node at (4.8,0.55) {comparison form};
\node (r2) at (5,0) {$\lambda$} child {node {$@$} child {node {$@$} child {node {$f$}} child {node[text=accent] {$\mathbf{0}$}}} child {node {$y$}}};
\draw[-{Stealth},thick,accent] (1.6,-1.2) -- node[above,font=\scriptsize]{project} (3.4,-1.2);
\node[anchor=west,align=left,text width=50mm,font=\footnotesize] at (7.1,-1.1) {The bound $x$ becomes index 0. Free $f$ and $y$ keep their identity. $\lambda z.\,f\,z\,y$ has the same form, so it is recognised as equal. Each term also carries a 32-bit summary of the free variables that may occur in it.};
\end{tikzpicture}
\caption{Named terms and their locally nameless comparison forms.}
\label{fig:nameless}
\end{figure}

\subparagraph*{Skipping subterms that cannot matter.} When a binder closes over a large body, the checker needs to know whether the bound variable occurs in it. Every term carries a 32-bit summary of the free variables that might occur inside; each variable maps to one of the 32 bits according to its number. A clear bit settles the question without visiting the body. A set bit may be a false alarm, in which case the checker walks the term. \Cref{sec:shortening} shows how a producer can number variables to make false alarms rarer.

\subparagraph*{Hints are only suggestions.} The launcher runs a quick vectorised scan over the file and proposes where definitions are, so that the checker can match them with the required declarations. The checker validates each proposal. A wrong hint can only cause a rejection.

\subparagraph*{Memory pages.} Checking FLT touches about 12\,GB of memory in a fairly random pattern, so address translation matters. With transparent huge pages (2\,MB instead of 4\,kB) the same checker runs about 20\% faster. This is a property of the operating system, not of the proof: the x86 model treats memory as flat, and the verified bytes are identical with and without huge pages.

\section{Shortening the Fermat certificate}
\label{sec:shortening}

Since the checker trusts nothing in the certificate, a shorter certificate is as good as the original, provided it passes. We set ourselves a challenge in the style of the Micromath four-colour work~\cite{micromath4ct}: keep the task and the checker binary fixed, and minimise the number of claims in a complete file that both our checker and the unmodified C checker accept from scratch. A new lemma has to pay for its own proof, and every candidate is pruned and rechecked as a whole, so overlapping savings are never counted twice. \Cref{fig:shortening} shows the result.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  xbar, width=0.86\textwidth, height=58mm,
  xmin=0, xmax=125,
  xlabel={millions of claims},
  ytick=data, y dir=reverse,
  yticklabels={original pruned proof,seven rewriting passes,new norm proofs,sharing derivations,learned lemmas,merge and prune},
  yticklabel style={font=\small},
  bar width=7pt,
  nodes near coords, nodes near coords align={horizontal},
  every node near coord/.append style={font=\scriptsize},
  point meta=explicit symbolic,
  axis lines*=left, xmajorgrids, grid style={gray!25},
  enlarge y limits=0.12]
\addplot[fill=accent!70,draw=accent] coordinates {
  (109.639392,0) [109.6M]
  (80.136980,1) [80.1M]
  (63.586720,2) [63.6M]
  (57.093297,3) [57.1M]
  (53.023789,4) [53.0M]
  (52.629113,5) [52.6M]};
\end{axis}
\end{tikzpicture}
\caption{Claims in complete FLT certificates, in order of production. Each bar is a whole proof accepted by both checkers. The final step, variable placement, keeps the claim count at 52,629,113.}
\label{fig:shortening}
\end{figure}

\subparagraph*{Removing repeated work.} The first seven passes work on the exported proof itself. Many derivations re-prove facts that are already in the archive, sometimes with fewer hypotheses, or prove instances of general theorems proved earlier. Pointing later uses at the earlier proof, or replacing a derivation by a single substitution into a general theorem, and then pruning, removed 29.5 million claims.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  xbar, width=0.78\textwidth, height=66mm,
  xmin=0, xmax=80, bar shift=0pt,
  nodes near coords align={horizontal},
  xlabel={share of the 80.1M claims after the first seven passes (\%)},
  ytick={0,...,8}, y dir=reverse,
  yticklabels={\texttt{FLT/cyclotomic\_class.ml},\texttt{Elliptic/ecthreefive.ml},\texttt{Library/ringtheory.ml},\texttt{Multivariate/metric.ml},\texttt{Elliptic/rsfamily.ml},\texttt{Multivariate/integration.ml},\texttt{Library/grouptheory.ml},\texttt{Multivariate/topology.ml},{2,991 other files}},
  yticklabel style={font=\scriptsize},
  bar width=6pt,
  nodes near coords, point meta=explicit symbolic,
  every node near coord/.append style={font=\scriptsize,anchor=west},
  axis lines*=left, xmajorgrids, grid style={gray!25},
  enlarge y limits=0.07]
\addplot[fill=trusted!70,draw=trusted] coordinates {(23.57,0) [23.6\%]};
\addplot[fill=accent!60,draw=accent] coordinates {(1.43,1) [1.4\%] (1.28,2) [1.3\%] (0.99,3) [1.0\%] (0.97,4) [1.0\%] (0.80,5) [0.8\%] (0.76,6) [0.8\%] (0.75,7) [0.8\%]};
\addplot[fill=gray!30,draw=gray] coordinates {(69.45,8) [69.4\%]};
\end{axis}
\end{tikzpicture}
\caption{Where the claims come from, by HOL Light source file, after the first seven shortening passes. One file, and within it essentially one theorem, accounts for almost a quarter of the proof. The rest is a long, thin tail.}
\label{fig:attribution}
\end{figure}

\subparagraph*{Finding the expensive mathematics.} We then attributed every surviving claim to the source file and HOL Light binding that produced it. One theorem stood out. \href{https://github.com/hol-light-family/Fermat/blob/65219203458bc475f762099ebee7ca2dec060843/FLT/cyclotomic_class.ml\#L811}{\code{CYCLOTOMIC\_FIELD\_PID\_13}}, the statement that the ring of integers of $\mathbb{Q}(\zeta_{13})$ is a principal ideal domain, accounted for 18.4 million of the 81.2 million claims at that stage, 22.7\% of the whole proof (\cref{fig:attribution}). Its proof enumerates prime ideals below a bound of 5,950 and exhibits a generator for each by checking 62 norm identities. Each identity multiplies twelve Galois conjugates of a polynomial in $\zeta$, and the original proof expanded these products in full before simplifying.

The fix uses an equation that is already available. The proof works under the hypothesis $1 + x + \dots + x^{12} = 0$, and multiplying by $x - 1$ gives $x^{13} = 1$ without any division. So $x^8 \cdot x^9 = x^{17} = x^4$. We prove each reduction $x^n = x^{n \bmod 13}$ once, cache it, and reduce after every multiplication. Intermediate polynomials then never exceed degree 24 before reduction, or degree 12 after (\cref{fig:degree}). The new proofs keep the original witnesses, bound and Galois argument, and prove exactly the same identities. Claims private to the 62 identities fell from about 17.6 million to under one million, and the whole proof shrank by 16.55 million claims.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.55\textwidth, height=50mm,
  xlabel={factors multiplied so far}, ylabel={degree in $x$ (upper bound)},
  xmin=1, xmax=12, ymin=0, ymax=150, xtick={1,...,12},
  legend style={font=\scriptsize,at={(1.03,0.5)},anchor=west,draw=none,fill=white,cells={anchor=west,align=left}},
  tick label style={font=\scriptsize}, label style={font=\small},
  grid=major, grid style={gray!20}]
\addplot[thick,trusted,mark=*,mark size=1.3pt] coordinates {(1,12)(2,24)(3,36)(4,48)(5,60)(6,72)(7,84)(8,96)(9,108)(10,120)(11,132)(12,144)};
\addlegendentry{expand fully,\\ reduce at the end}
\addplot[thick,proved,mark=square*,mark size=1.3pt] coordinates {(1,12)(2,24)(3,24)(4,24)(5,24)(6,24)(7,24)(8,24)(9,24)(10,24)(11,24)(12,24)};
\addlegendentry{reduce after each step,\\ before reduction}
\addplot[thick,proved,dashed,mark=none] coordinates {(1,12)(12,12)};
\addlegendentry{reduce after each step,\\ after reduction}
\end{axis}
\end{tikzpicture}
\caption{Why reducing early helps, for a product of twelve polynomials of degree at most 12 in $x$. Expanding everything first produces polynomials of growing degree, with ever more terms for the ring normaliser to prove equal. Reducing with $x^{13} = 1$ after each multiplication keeps every intermediate polynomial small. The actual identities in the FLT proof follow this pattern; the bounds shown are for illustration.}
\label{fig:degree}
\end{figure}

\subparagraph*{Learning lemmas.} Many small derivations have the same shape. Suppose several proofs extract the second conjunct of a hypothesis and then the first conjunct of that. One can prove $p \wedge (q \wedge r) \vdash q$ once, with $p, q, r$ as variables, and obtain each concrete instance with one substitution. Our lemma producer finds such patterns by marking which parts of each term the inference rules actually inspect, replacing the uninspected parts by variables, grouping candidates by the resulting sequent, and keeping a lemma only when the whole-file count goes down. Similar questions about recurring proof structure are studied by Wernhard and Zombori for Metamath~\cite{wernhard2025}. Together with sharing via a discrimination-tree index of earlier conclusions and a final merge of identical sequents, this phase removed another 11.0 million claims.

\subparagraph*{Helping the checker.} The last pass does not change the claims at all. It renumbers variables so that variables that often meet under the same binder get different bits in the 32-bit summaries of \cref{sec:fast}. This cut the checker's visits inside binders from 225.6 to 159.3 million, a reduction of 29.4\%.

In total the certificate went from 109,639,392 to 52,629,113 claims, 52.00\% fewer, and from 3.9 to 2.0\,GB. All producers are untrusted programs. They are free to be heuristic, and they were.

\section{Evaluation}
\label{sec:evaluation}

All timings are on one core of an Intel Xeon Platinum 8173M (2.0\,GHz, released in 2017) running Ubuntu 24.04. The machine is old by current standards and was shared with other jobs throughout, with no control over frequency scaling, so its absolute times are pessimistic. Alternating the two programs within each pair controls for this when we compare our checker with the C checker, but not when our numbers are set against measurements made elsewhere; the laptop rerun below gives a second, newer machine for scale. Each measurement is a fresh process, from start-up to exit, with the input file already in the page cache. For each row of \cref{tab:paired} we ran our checker and the C checker alternately on the same file, changing which program went first, and report medians and the median of the per-pair ratios. The C checker is Bernstein's release 20261122. For the huge-page rows we used a variant of it that reserves its growing arrays in advance, because in an earlier measurement Linux gave the unmodified program huge pages for only about 18\% of its memory. With that change both programs had more than 99.3\% coverage.

\begin{table}[t]
\caption{Paired single-core comparisons. Four pairs per row on the published 52.6M-claim certificate, five on the original 109.6M-claim proof. Memory is peak resident set size. ``Cold'' rows start with the file evicted from the page cache; ``zstd'' includes decompressing a 1.1\,GB compressed copy. The last two rows are four pairs each on the author's laptop, pinned to one performance core; memory was not recorded there.}
\label{tab:paired}
\centering\small
\begin{tabular}{@{}llrrrr@{}}
\toprule
Certificate & Memory policy & ours (s) & C (s) & ratio & memory (GiB) \\
\midrule
52.6M claims & huge pages & \textbf{29.89} & 68.65 & 0.439 & 11.6 / 12.3 \\
52.6M claims & default & 37.47 & 75.70 & 0.497 & 11.4 / 12.3 \\
109.6M claims & huge pages & 58.75 & 127.92 & 0.460 & 20.9 / 22.0 \\
109.6M claims & default & 72.89 & 136.87 & 0.534 & 20.2 / 22.0 \\
109.6M claims & default, cold & 76.33 & 138.29 & 0.552 & 20.2 / 22.0 \\
109.6M claims & default, zstd & 82.94 & 145.93 & 0.571 & 20.2 / 22.0 \\
\midrule
52.6M, laptop & huge pages & \textbf{14.98} & 35.27 & 0.424 & -- \\
52.6M, laptop & default & 18.12 & 39.63 & 0.458 & -- \\
\bottomrule
\end{tabular}
\end{table}

Our checker was faster in every pair. On the published certificate the per-pair ratios ranged from 0.430 to 0.441 with huge pages and from 0.491 to 0.500 without. It also uses slightly less memory. Note that our checker does more work than the C checker: it also checks the 26 required declarations and compares the final claim with the independently specified goal. The C checker accepts, for example, a proof of \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/int.ml\#L2623}{\code{ONE\_OR\_PRIME}} labelled \href{https://github.com/hol-light-family/Fermat/blob/65219203458bc475f762099ebee7ca2dec060843/FLT/fermat_last_theorem.ml\#L62}{\code{FERMAT\_LAST\_THEOREM}}. Ours rejects it.

\Cref{fig:times} puts these numbers next to those of \cref{tab:landscape} on a logarithmic scale. The faint bars measure different work, some of it on other machines, and should be read as orders of magnitude only.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  xbar, xmode=log, width=0.82\textwidth, height=94mm,
  xmin=10, xmax=200000, log basis x=10,
  xlabel={seconds on one core (log scale)},
  ytick={0,...,12}, y dir=reverse, bar shift=0pt,
  yticklabels={{ours, 52.6M, laptop},{C, 52.6M, laptop},{ours, 52.6M, huge pages},{ours, 52.6M, default},{C, 52.6M, default},{ours, 109.6M, default},{C, 109.6M, default},{C, 20 segments},{Candle, 20 segments},{HOL Light, loading scripts$^\ast$},{HOL Light replay$^\ast$},{Lean kernel, comparator$^\ast$},{HOL Light replay, our server}},
  yticklabel style={font=\scriptsize},
  bar width=5.5pt,
  nodes near coords, point meta=explicit symbolic,
  every node near coord/.append style={font=\scriptsize},
  axis lines*=left, xmajorgrids, grid style={gray!25},
  enlarge y limits=0.07]
\addplot[fill=proved!35,draw=proved] coordinates {
 (14.98,0) [15.0\,s]};
\addplot[fill=trusted!30,draw=trusted] coordinates {
 (35.27,1) [35.3\,s]};
\addplot[fill=proved!70,draw=proved] coordinates {
 (29.89,2) [29.9\,s] (37.47,3) [37.5\,s] (72.89,5) [72.9\,s]};
\addplot[fill=trusted!60,draw=trusted] coordinates {
 (75.70,4) [75.7\,s] (136.87,6) [137\,s] (238.35,7) [238\,s]};
\addplot[fill=gray!25,draw=gray] coordinates {
 (3597.1,8) [1.0\,h] (14400,9) [4\,h] (15840,10) [4.4\,h] (53160,11) [14.8\,h] (61483,12) [17.1\,h]};
\end{axis}
\end{tikzpicture}
\caption{Single-core times. Green: our verified checker. Orange: Bernstein's unverified C checker. The two light bars at the top are the author's 2024 laptop, both with huge pages; the other green and orange bars are the benchmark server. Grey: other systems doing different work, either on the unpruned 20-segment trace, or building the proof, or checking the separate Lean proof. Bars marked $^\ast$ are other groups' figures from their own machines; the rest are ours on the shared server. The two HOL Light replays of the same trace differ by a factor of about four.}
\label{fig:times}
\end{figure}

\subparagraph*{An independent rerun on a laptop.} The author followed the repository's instructions on his own notebook, a Dell XPS 13 9350 with an Intel Core Ultra 7 258V processor (Lunar Lake, 2024), 32\,GiB of LPDDR5X memory at 8533\,MT/s, Ubuntu 25.04 and Linux 6.14. He built the checker, confirmed that its code hashes to the proved image, downloaded the certificate and checked its hash, then built Bernstein's checker and the reserved-allocation variant from the pinned HOLTrace release. He ran four alternating pairs per memory policy, all pinned to the same performance core (last two rows of \cref{tab:paired}). With huge pages our checker took between 14.93 and 15.00\,s, median 14.98\,s, against a median of 35.27\,s for C; the per-pair ratios ranged from 0.414 to 0.427. Without page advice the medians were 18.12\,s and 39.63\,s, with ratios from 0.444 to 0.468. Six earlier unpinned runs with huge pages had given a median of 14.84\,s. Every run of either checker accepted the file. Both programs ran about twice as fast as on the benchmark server, and the gap between them was, if anything, slightly wider.

\subparagraph*{Try it yourself.} The certificate is a 548\,MB download~\cite{repo}. On any x86-64 Linux machine with 16\,GB of memory, GCC, binutils, Make, Python and zstd, the following builds the checker, confirms that its code is the proved image, downloads the certificate, checks two hashes and runs the check. It needs no HOL Light. (The full hashes are in the repository; we abbreviate them here.)

\begin{lstlisting}
url=https://github.com/JUrban/verified-holtrace
git clone $url && cd verified-holtrace && make checker
objcopy -O binary -j .ht_start build/verified-holtrace checker.image
sha256sum checker.image                         # a34525426b61...
curl -fLO $url/releases/download/fermat-sparse-v1/fermat-sparse.50.zst
zstd -d fermat-sparse.50.zst && sha256sum fermat-sparse.50  # edd76851f0e8...
time build/verified-holtrace --huge-pages fermat fermat-sparse.50
# accepted fermat statement with 26 declaration checks
\end{lstlisting}

On a fresh clone the build takes a few seconds. Replaying the machine-code proof and regenerating the certificate from the HOL Light sources are also scripted, but take hours and much more memory.

\section{What does success mean mathematically?}
\label{sec:meaning}

\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L29}{\code{HT\_START\_MACHINE}} gives a \emph{derivation}: a syntactic object in a formal calculus. Two further corollaries connect it to meaning. The first says that if a universe of sets is available that provides a small infinite domain, then the checked theory has a model and the goal is true in every model of it. The construction follows the treatment of definitions by Kumar et al.~\cite{kumar2014,kumar2016}: each new constant is interpreted by its defining term and each new type by the subset its predicate cuts out, which is nonempty because the file had to prove a witness. The second corollary, under the same assumption, gives FLT stated with HOL Light's own natural numbers, addition and exponentiation. It uses the pinned definition of \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L61}{\code{num}} as the least set closed under a successor-like injection, and the pinned recursion equations of the arithmetic operations.

Can the assumption be removed? Probably not inside HOL Light itself. A universe with an infinite small domain is enough to build models of HOL with the axiom of infinity, and by G\"odel's second incompleteness theorem a consistent HOL cannot be expected to prove that such models exist. We have not formalised that reduction, so we claim no independence result. What we do prove is this. A universe whose small sets are all finite exists outright inside HOL Light, built from codes over \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L61}{\code{num}}, so the interface is not vacuous. And a universe with an infinite small set exists given types $D$ and $J$ with $D$ infinite, $|D| < |J|$, and $|\mathcal{P}(S)| < |J|$ for every $S$ with $|S| < |J|$. These are the bounds of a commented-out alternative in Harrison's \href{https://github.com/jrh13/hol-light/tree/18bf208633d206f69a63d7691630ed5ade0626fb/Model}{\code{Model}} development of HOL Light, which accompanies his work on self-verification~\cite{harrison2006self}.

\section{Related work}
\label{sec:related}

\subparagraph*{Verified kernels and checkers for HOL.} Harrison formalised HOL Light's logic in HOL Light and proved consistency results, distinguishing the finite and infinite cases~\cite{harrison2006self}. Kumar, Arthan, Myreen and Owens gave a semantics of HOL with definitions and verified a kernel implementation down to machine code through the CakeML compiler~\cite{kumar2014,kumar2016}. Candle extends this to a complete HOL Light-compatible prover with a machine-code soundness theorem~\cite{candle2022}. Abrahamsson used the verified kernel to build a checker for OpenTheory articles~\cite{abrahamsson2020,hurd2011}; this is the closest precedent for combining a file reader with a logical guarantee. We differ in three ways: we prove hand-written machine code directly rather than going through a verified compiler, we target an existing compact trace format, and the task fixes the meaning of the symbols in the goal. We used Candle as an independent cross-check during development, through an unverified \holtrace{} adapter.

\subparagraph*{Machine-code verification.} Myreen and Gordon developed Hoare logics for realistically modelled machine code~\cite{myreen2007}. s2n-bignum applies this style of reasoning, in HOL Light, to cryptographic arithmetic used in AWS's cryptographic libraries~\cite{s2nbignum,mazzucato2025}. Here the same machinery verifies a parser and proof checker whose input is an arbitrary file of several gigabytes.

\subparagraph*{Fast proof checking.} \code{cake\_lpr} is a CakeML-verified checker for SAT proofs that is fast enough for competition use~\cite{cakelpr2021}. Metamath Zero designs a logic and a binary format around very fast verified checking~\cite{carneiro2019mm0}. For Lean, several independent kernels exist; Lean4Lean is written in Lean itself and is on its way to being verified~\cite{lean4lean}, and nanoda is an independent kernel in Rust, which was used to recheck the Lean FLT proof~\cite{fermatlean}. Unlike Metamath Zero we keep an existing format, so the very same bytes can be given to an independent unverified checker throughout development.

\subparagraph*{Shortening proofs.} The fixed-challenge methodology, including the rule that a new argument must be priced by writing out the complete proof, comes from the Micromath four-colour work~\cite{micromath4ct,olsak4ct}. Ol\v{s}\'{a}k has since opened a proof minimization contest with fixed Micromath challenges for the Cantor--Bernstein, Jordan curve and four-colour theorems, scored by the number of proof steps; the shortest four-colour proof so far has 599 million steps, against 2.64 billion for the baseline~\cite{olsakcontest}. Vysko\v{c}il, Stanovsk\'{y} and Urban compressed automatically found proofs by inventing new definitions for repeated term patterns, which they located with substitution trees~\cite{vyskocil2010}. Wernhard and Zombori study recurring proof structure and grammar-based compression for Metamath~\cite{wernhard2025}.

\section{Limitations and future work}
\label{sec:limits}

\subparagraph*{Completeness.} The checker accepts one inference per claim, which the upstream format does not require. It has fixed table capacities, and the type-instantiation matcher gives up after $2^{26}$ visits, which a heavily shared term could exceed. None of these affects soundness, but they mean some valid traces are rejected.

\subparagraph*{Who checks the checker?} Since the theorem quantifies over all tasks, the checker can be asked to check the proof of its own correctness. We exported the complete HOL Light proof of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\code{HT\_START\_TASK\_MACHINE}} for two builds, each starting from HOL Light's bootstrap with nothing imported: about 14.1 million claims (482\,MB) per build after pruning. Each task fixes the goal, the three axioms and 1,814 declarations, 997 of them from s2n-bignum: the instruction decoder, the x86 step relation, memory and registers. A proof that defines any of these differently is rejected. The Fermat build rejects its own proof, because checking the definition of part of its own code fills its 3,072-entry work list. A build with room for 24,576 entries accepted both proofs, including the one about its own bytes, in about 18 seconds each, and the same executable checks the Fermat certificate as fast as the release build. The two goals are identical, yet swapping the proofs makes both checks fail at the first of 38 differing definitions. A faulty checker could of course accept a faulty proof of its own soundness, so the useful evidence is that HOL Light, Bernstein's C checker (which checks the inferences only) and Candle also accepted both files. Candle needed extra kernel steps in one section with heavily shared terms. \Cref{app:self} gives the details.

\subparagraph*{Towards one second.} The certificate still has more than 50 million claims. At the current rate even a tenfold reduction in size would leave a few seconds of work. A study of liveness in the original proof found that at most 3.5\% of named terms and 0.24\% of theorem bodies are live at any time, which suggests a checker that reclaims memory could have a much smaller working set; our first experiments show memory savings but no speed-up yet. A segmented version of the reference checker that composes independently checked pieces is proved at the functional level and would allow parallel checking. On the producer side, the largest savings so far came from changing a single expensive proof, and a systematic search for such proofs is the obvious next step.

\section{Conclusion}

A verified proof checker does not have to be slow. Writing the checker directly in machine code and proving that code correct let us design for speed and for proof at the same time, and the result checks a complete, independently specified proof of Fermat's Last Theorem from the axioms of higher-order logic in under thirty seconds on one core of a server, and in fifteen seconds on a 2024 laptop. A build with a larger work list also checks the complete proof of its own correctness in under twenty seconds. Because the checker trusts nothing in the proof file, the proof itself became something to optimise, and the shortest certificate is about half the size of the original. Fast, trustworthy rechecking matters more as proofs are increasingly produced by machines: when every candidate proof must be checked, and anyone should be able to recheck a landmark theorem on an ordinary computer, the checker has to be both small enough to trust and fast enough to use.

\subparagraph*{Acknowledgements.}
We thank Daniel J.\ Bernstein for the \holtrace{} format, the C checker and the pruner, and for proposing the two-file interface described in \cref{app:goals}, and John Harrison and the HOL Light and s2n-bignum contributors for the prover, the x86 model and the \href{https://github.com/jrh13/hol-light/tree/18bf208633d206f69a63d7691630ed5ade0626fb/Model}{\code{Model}} development. We thank the authors of the HOL Light Fermat formalization, and through them the Lean FLT projects whose arguments they ported in part. We also thank the CakeML and Candle teams, and Mirek Ol\v{s}\'ak and the Micromath project. Every number in the paper is taken from the public repository at evidence revision \href{https://github.com/JUrban/verified-holtrace/tree/a636f236b123dbb12b2444fcba726f950b029131}{\code{a636f236}}, except the laptop timings in \cref{sec:evaluation}, which the author measured independently; the raw output and machine details are archived in \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/benchmark/laptop-xps13.txt}{\code{benchmark/laptop-xps13.txt}}. The companion guide in \cref{app:guide} refers to revision \href{https://github.com/JUrban/verified-holtrace/tree/c51d02a5ff7450970011f755d38aeca809b6ab46}{\code{c51d02a}}. The self-check results in \cref{sec:limits} come from later revisions, with the proofs in release \href{https://github.com/JUrban/verified-holtrace/releases/tag/self-check-v1}{\code{self-check-v1}} (revision \href{https://github.com/JUrban/verified-holtrace/tree/b09e48823ffe3506508fa6d6ff6716291c85793e}{\code{b09e4882}}) and the single-executable comparison in \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/benchmark/deep-fermat.json}{\code{benchmark/deep-fermat.json}}; \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2263}{\code{make self-check-cross}} repeats the checks. \Cref{app:goals} refers to revision \href{https://github.com/JUrban/verified-holtrace/tree/9c0e7bbf3fa548d8397988b877d1c7dc9bb1d3cb}{\code{9c0e7bb}}.

\subparagraph*{Use of generative AI.}
This work made substantive use of generative AI. The AI agent Astra (version 6.3) wrote the checker's x86-64 assembly code, the HOL Light proofs of its correctness, the measurement scripts and the proof-shortening programs, ran the experiments, wrote the repository documentation and a first draft of the paragraph on the checker's own proof, working from the author's prompts; \cref{app:effort} reports what its session used. Claude Opus 5.5 (Anthropic) reviewed the repository during development and suggested changes, and in December 2026 drafted the text of this paper, including the companion guide and the discussions in \cref{app:guide,app:why,app:self,app:effort}, its figures and its bibliography entries from the repository and the development history. Claude Opus 5.6 reviewed the goals interface while Astra built it and suggested several of its rules, drafted \cref{app:goals} and its two figures, and reorganised the introductory documentation of the repository. All sixteen figures were generated in this way, as TikZ and pgfplots code contained in the \LaTeX{} source; the plotted values come from the repository files and published sources cited in the text, and the bounds in \cref{fig:degree} are illustrative, as its caption states. The correctness results do not depend on these tools: they are HOL Light theorems that replay from an empty session, and the measurements are archived in the repository. The author directed the work, ran the independent laptop measurements, reviewed and edited the text, checked the figures against their data, checked every reference against its source, and takes full responsibility for the content.

\bibliography{paper}

\appendix
\sloppy
\section{A companion guide to the formalization}
\label{app:guide}

This appendix is for readers who want to open the proof files themselves. It is meant to be read next to the repository. Every reference of the form \src{proof/startup_machine.ml}{14} is a link to that line at revision \href{https://github.com/JUrban/verified-holtrace/tree/c51d02a5ff7450970011f755d38aeca809b6ab46}{\id{c51d02a}} (20 December 2026), so the line numbers stay valid even as the repository moves on. The guide does not replace the files. It says what to read, in what order, and what each piece means, and it shows the definitions that carry the meaning. The repository's own notes (\file{HOW_IT_WORKS.md}, \file{SOUNDNESS.md} and \file{DESIGN.md}) give further detail, often organised by the stage of development at which a result was proved.

The main theorem, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}}, depends on 709 files in \file{proof/}, loaded in dependency order by \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/hol_loader.ml\#L115}{\id{needs}} commands. Together they have 82,334 lines, with roughly 3,700 theorems proved by \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/tactics.ml\#L907}{\id{prove}} and 1,900 definitions. The checker's assembly source is in \file{src/}. From an empty HOL Light session the proof replays in about 45 minutes. Most of this bulk is machine-level bookkeeping: which registers and memory a block of code may change, that buffers do not overlap, that offsets stay in range. The logical core is small and can be read in an afternoon. We point to that core first.

\subsection{Reading HOL Light}
\label{app:reading}

The files are HOL Light scripts, which are OCaml programs that build theorems. A reader who knows some logic needs only a few conventions, collected in \cref{tab:notation}. Three kinds of command matter.
\begin{itemize}
\item \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/drule.ml\#L575}{\id{new_definition}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/recursion.ml\#L100}{\id{new_recursive_definition}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/ind_defs.ml\#L415}{\id{new_inductive_definition}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/ind_types.ml\#L1910}{\id{define_type}} introduce constants, recursive functions, inductively defined relations and datatypes. The statement in backquotes \emph{is} the definition.
\item \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/tactics.ml\#L907}{\id{prove}} takes a statement in backquotes and a tactic, and proves a theorem. The tactic is a proof script that the HOL Light kernel runs to construct the theorem. To understand \emph{what} is proved you need only the statement and the definitions it mentions, so you can skip the tactics. If the script were wrong, the file would not load.
\item \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/hol_loader.ml\#L115}{\id{needs "file.ml"}} loads another file once. The files can therefore be read in any order, but each one builds on the files it names.
\end{itemize}
Names starting with \id{ht_} are definitions of this project and names starting with \id{HT_} are its theorems. A name ending in \id{_mc} is a list of machine-code bytes. A name ending in \id{_spec} is an OCaml variable holding a statement that is proved a few lines later, usually because the same statement is used twice. Partial functions return options: \id{SOME x} or \id{NONE}, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/read.ml\#L114}{\id{ht_bind}} (\src{proof/read.ml}{114}) sequences them, so that any \id{NONE} along the way makes the whole computation \id{NONE}.

\begin{table}[t]
\caption{HOL Light notation used in the excerpts.}
\label{tab:notation}
\centering\footnotesize
\begin{tabular}{@{}ll@{\quad}ll@{}}
\toprule
\lstinline|!x. P| & for all $x$, $P$ & \lstinline|\x. t| & $\lambda x.\, t$ \\
\lstinline|?x. P| & there exists $x$ with $P$ & \lstinline|@x. P| & a chosen $x$ with $P$ \\
\lstinline|/\|, \lstinline|\/|, \lstinline|~| & and, or, not & \lstinline|f x y| & $f$ applied to $x$ and $y$ \\
\lstinline|==>|, \lstinline|<=>| & implies, if and only if & \lstinline|x:num| & $x$ has type \lstinline|num| \\
\lstinline|[a;b]|, \lstinline|CONS a l| & lists & \lstinline|MEM x l|, \lstinline|ALL P l| & member, all elements \\
\lstinline|APPEND|, \lstinline|MAP|, \lstinline|EL i l| & list operations & \lstinline|FST|, \lstinline|SND|, \lstinline|(a,b)| & pairs \\
\lstinline|word 1|, \lstinline|val w| & machine word, its value & \lstinline|int64|, \lstinline|byte| & 64-bit, 8-bit words \\
\lstinline|read RAX s| & \lstinline|RAX| in state \lstinline|s| & \lstinline|memory :> bytes64 a| & 8 bytes at \lstinline|a| \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Two foundations borrowed from others}
\label{app:foundations}

\subparagraph*{Harrison's model of HOL.} HOL Light ships a formalization of its own logic in \hol{Model/syntax.ml}{9}. It defines HOL types and terms as an ordinary datatype, a \emph{deep embedding}:
\begin{lstlisting}
type = Tyvar string | Bool | Ind | Fun type type
term = Var string type | Equal type | Select type
     | Comb term term | Abs string type term
\end{lstlisting}
together with typing, substitution, alpha-equivalence and an inductive provability relation \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L624}{\id{|-}} with the ten rules of HOL Light (\hol{Model/syntax.ml}{624}). Two things are missing from this syntax: constants other than equality and choice, and type operators other than \id{bool}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L16}{\id{ind}} and the function arrow. A proof of Fermat's Last Theorem needs thousands of both. The development encodes them without changing Harrison's datatype.
\begin{itemize}
\item A user variable \id{x} becomes \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L30}{\id{Var ("v"^x) ty}} and a defined constant \id{c} becomes \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L30}{\id{Var ("c"^c) ty}}, through \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/named.ml\#L6}{\id{ht_user}} and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/named.ml\#L7}{\id{ht_const}} (\src{proof/named.ml}{6}). The two namespaces can never collide, and the inference rules that abstract or substitute variables accept only the \id{v} kind.
\item The $k$-th type operator applied to arguments $t_1,\dots,t_n$ becomes \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L9}{\id{Fun Ind (Fun (ht_stamp k) (ht_tyargs [t1;...;tn]))}} (\src{proof/type_stamp.ml}{13}), where \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_stamp.ml\#L6}{\id{ht_stamp k}} is a chain of $k$ arrows over \id{bool} and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_stamp.ml\#L9}{\id{ht_tyargs}} is a chain ending in \id{bool} (\cref{fig:stamp}). The raw \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L9}{\id{Ind}} leaf is reserved for this marker. Every ordinary type is built without it (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L22}{\id{HT_ENCODE_NO_MARKER}}, \src{proof/type_translation.ml}{22}), so an encoded operator can never be confused with a function type. HOL's own type of individuals is then simply operator 0, named \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L16}{\id{ind}}.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  every node/.style={font=\small\ttfamily,inner sep=1.5pt},
  level distance=8mm,
  level 1/.style={sibling distance=34mm},
  level 2/.style={sibling distance=24mm},
  level 3/.style={sibling distance=16mm},
  level 4/.style={sibling distance=12mm},
  edge from parent/.style={draw,thin}]
\node {Fun}
  child {node[text=trusted] {Ind}}
  child {node {Fun}
    child {node[text=accent] {Fun}
      child {node[text=accent] {Bool}}
      child {node[text=accent] {Bool}}}
    child {node {Fun}
      child {node {A}}
      child {node {Fun}
        child {node {B}}
        child {node {Bool}}}}};
\node[font=\scriptsize,align=left,text width=58mm,anchor=west] at (3.2,-1.2)
  {The pair type \texttt{A\#B} is operator~1 applied to \texttt{A} and \texttt{B}. The orange \texttt{Ind} marks an operator, the blue part is \texttt{ht\_stamp 1} (the operator number), and the rest lists the arguments.};
\end{tikzpicture}
\caption{How a type operator is encoded in Harrison's syntax (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_stamp.ml\#L13}{\id{ht_tyapp}}). The direct calculus of \cref{app:statement} has a separate constructor \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{HAppT k args}} for the same type, and a translation proof shows that both views agree.}
\label{fig:stamp}
\end{figure}

\subparagraph*{The s2n-bignum model of x86-64.} The machine side uses the x86-64 semantics of s2n-bignum, a HOL Light library that AWS uses to verify cryptographic code. A processor state \id{s} has registers, flags and memory, read and written through \emph{components}: \id{read RAX s} is the value of \id{RAX}, and \id{read (memory :> bytes64 a) s} is the 8-byte word at address \id{a}. One step of execution is the relation \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L4455}{\id{x86 s s'}} (\sbn{x86/proofs/x86.ml}{4455}): decode the bytes at the instruction pointer with the verified decoder \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/decode.ml\#L1832}{\id{decode}} (\sbn{x86/proofs/decode.ml}{1832}), advance \id{RIP} past the instruction and execute it. Three judgements are built on this relation in \sbn{common/relational.ml}{1070}.
\begin{lstlisting}
eventually step P s   (* inductive *)
  <=> P s \/ ((?s'. step s s') /\ !s'. step s s' ==> eventually step P s')
hoare step pre post
  <=> !s. pre s ==> eventually step post s
ensures step pre post frame
  <=> !s. pre s ==> eventually step (\s'. post s' /\ frame s s') s
\end{lstlisting}
The first line is a paraphrase of the inductive definition; the other two are definitions (\sbn{common/relational.ml}{1210} and \sbn{common/relational.ml}{1247}). Because \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1070}{\id{eventually}} is inductive, a proof of it is a well-founded argument that execution cannot get stuck or run forever before \id{P} holds. This is where termination comes from. In \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1247}{\id{ensures}}, the \emph{frame} lists what the code may change, written with \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L630}{\id{MAYCHANGE}} (\sbn{common/relational.ml}{630}); everything else is preserved. The proof tools that matter for reading are \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/decode.ml\#L4028}{\id{define_assert_from_elf}}, which defines a byte list and checks it against an object file, \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L3137}{\id{X86_MK_EXEC_RULE}}, which decodes such a list into instructions once and for all, and \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L6181}{\id{X86_SIM_TAC}}, which symbolically executes a given range of those instructions.

\subsection{A map of the development}
\label{app:map}

\Cref{fig:map} shows the layers and the theorems that join them. Read it from the bottom: the top-level theorem is about bytes and machine states, and each lower layer explains what a successful run means in more logical terms. \Cref{tab:map} lists the files that carry each layer. The file names follow the assembly routines they verify, so \src{proof/merge_set.ml}{213} is about \file{src/merge.S}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  lay/.style={draw=proved,fill=proved!8,rounded corners=2pt,text width=60mm,align=center,font=\small,minimum height=8mm},
  arr/.style={-{Stealth[length=2mm]},thick,proved},
  lab/.style={font=\scriptsize,align=left,anchor=west,text width=50mm}]
\node[lay] (m) at (0,0) {the linked image, 26,621 bytes};
\node[lay] (t) at (0,-1.35) {the typed driver, record by record};
\node[lay] (r) at (0,-2.7) {the reference checker \id{ht_full_check}};
\node[lay] (x) at (0,-4.05) {derivations \id{ht_xproof} over Harrison's terms};
\node[lay,draw=accent,fill=soft] (p) at (0,-5.4) {the direct calculus: \id{ht_task_result}};
\draw[arr] (m) -- (t); \draw[arr] (t) -- (r); \draw[arr] (r) -- (x); \draw[arr] (x) -- (p);
\node[lab] at (3.4,-0.675) {\id{HT_START_THEN}, \id{ht_check_start}: initializer and byte identity};
\node[lab] at (3.4,-2.025) {\id{HT_TD_LOOP}, \id{HT_TD_ALL_CASES}: each handler follows one reference step};
\node[lab] at (3.4,-3.375) {\id{HT_FULL_SOUND}: every accepted history is a derivation};
\node[lab] at (3.4,-4.725) {\id{HT_XPROOF_PLAIN}, \id{HT_TASK_PLAIN}: translation of the encoding};
\end{tikzpicture}
\caption{The layers of the proof and the theorems that connect them. The statement of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}} mentions only the top and bottom boxes.}
\label{fig:map}
\end{figure}

\begin{table}[t]
\caption{Where each layer lives. All paths are under \file{proof/} unless stated.}
\label{tab:map}
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{28mm}>{\raggedright\arraybackslash}p{58mm}>{\raggedright\arraybackslash}p{40mm}@{}}
\toprule
Layer & Main files & Key names \\
\midrule
Statement & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml}{\id{startup_machine.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml}{\id{typed_requirements.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_task.ml}{\id{typed_task.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L51}{\id{ht_task_check}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L69}{\id{ht_task_result}} \\ \addlinespace[2pt]
Direct calculus & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml}{\id{type_translation.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml}{\id{term_translation.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_view.ml}{\id{plain_view.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_rules.ml}{\id{plain_rules.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml}{\id{plain_context.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_theory.ml}{\id{plain_theory.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_rules.ml\#L21}{\id{ht_plain_derives}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L149}{\id{ht_pderives}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_theory.ml\#L38}{\id{ht_ptheory}} \\ \addlinespace[2pt]
Derivations over Model & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml}{\id{kernel.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_context.ml}{\id{type_context.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml}{\id{type_rules.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_derivation.ml}{\id{plain_derivation.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L22}{\id{ht_step}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L32}{\id{ht_xproof}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L77}{\id{ht_theory}} \\ \addlinespace[2pt]
Reference checker & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/read.ml}{\id{read.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/lines.ml}{\id{lines.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_parse.ml}{\id{full_parse.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml}{\id{full_claim.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml}{\id{full_stream.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml}{\id{claim_set.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L37}{\id{ht_full_record}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L109}{\id{ht_full_check}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L123}{\id{HT_FULL_SOUND}} \\ \addlinespace[2pt]
Representations & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml}{\id{dag.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/compact.ml}{\id{compact.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local.ml}{\id{local.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local_graph.ml}{\id{local_graph.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/free_mask.ml}{\id{free_mask.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/merge_set.ml}{\id{merge_set.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml\#L58}{\id{ht_key}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local.ml\#L44}{\id{ht_localize}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/free_mask.ml\#L10}{\id{ht_free_mask}} \\ \addlinespace[2pt]
Routines and rules & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/refl.ml}{\id{refl.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/trans.ml}{\id{trans.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/mkcomb.ml}{\id{mkcomb.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/deduct.ml}{\id{deduct.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/eqmp.ml}{\id{eqmp.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/abs_rule.ml}{\id{abs_rule.ml}}, \id{sclaim_*.ml}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/tclaim_step.ml}{\id{tclaim_step.ml}}, \id{seal_*.ml}, \id{expect_*.ml} & usually one main theorem per routine \\ \addlinespace[2pt]
Typed driver & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_stream.ml}{\id{typed_stream.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml}{\id{typed_loop.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_dispatch.ml}{\id{typed_dispatch.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_cases.ml}{\id{typed_cases.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_normal.ml}{\id{typed_normal.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_eof.ml}{\id{typed_eof.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml}{\id{typed_assembly.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L19}{\id{ht_td_contract}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L88}{\id{HT_TD_LOOP}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml\#L128}{\id{HT_TASK_MACHINE}} \\ \addlinespace[2pt]
Start-up and identity & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_data.ml}{\id{startup_data.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_code.ml}{\id{startup_code.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml}{\id{startup_entry.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml}{\id{typed_program.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml\#L51}{\id{ht_start_entry}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml\#L114}{\id{HT_TYPED_BYTES}} \\ \addlinespace[2pt]
FLT and semantics & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/fermat_goal.ml}{\id{fermat_goal.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml}{\id{plain_fermat.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_pins.ml}{\id{typed_pins.ml}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/host_fermat.ml}{\id{host_fermat.ml}}, \id{universe*.ml}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_model.ml}{\id{startup_model.ml}} & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L37}{\id{ht_pflt_goal}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/host_fermat.ml\#L64}{\id{HT_FLT_CHECK_ARITH}} \\ \addlinespace[2pt]
\bottomrule
\end{tabular}
\end{table}

\subsection{The statement, from the outside in}
\label{app:statement}

The theorem is at \src{proof/startup_machine.ml}{14}. With its 35 parameters it is long, but its shape is simple:
\begin{lstlisting}
!job a bs pc stack ... .
  ht_start_layout job a bs pc stack ...
  ==> hoare x86 (ht_start_entry job a bs pc stack ... ra b x y ...)
       (\s. ht_drive_return stack ra b x y (read RAX s) s /\
            (read RAX s = word 0 \/
             read RAX s = word 1 /\
             ?ds. ht_task_check job (MAP val bs) = SOME ds /\
                  ht_task_result job (MAP ht_translate ds)))
\end{lstlisting}
Here \id{job} is the task, \id{a} the address of the input bytes \id{bs}, \id{pc} the address of the code, \id{stack} the stack pointer, and \id{ra}, \id{b}, \id{x}, \id{y} the return address and the three callee-saved registers that must be restored. The remaining parameters name the regions of memory the caller provides. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L6}{\id{ht_start_layout}} (\src{proof/startup_machine.ml}{6}) collects the conditions on these parameters that do not depend on the state, such as sizes and the separation of regions. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml\#L51}{\id{ht_start_entry}} (\src{proof/startup_entry.ml}{51}) describes the entry state: the data, the initializer and the checker body at their addresses with \id{RIP} at the initializer, the arguments and input bytes, zeroed tables, and the task vectors in memory. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/drive.ml\#L152}{\id{ht_drive_return}} (\src{proof/drive.ml}{152}) says the code has returned to \id{ra} with the stack popped and \id{RBX}, \id{R12}, \id{R13} restored. The two interesting predicates are the last two.

\subparagraph*{What \id{ht_task_check} says.} The definition \src{proof/typed_requirements.ml}{51} runs the reference checker \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L109}{\id{ht_full_check}} of \cref{app:reference} on the bytes, with the task's three axioms as the only permitted ones. It then requires two things: the last claim is the task's goal with no hypotheses, and every required declaration of the task occurs in the checked history (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L24}{\id{ht_task_anchors}}). The result is the history \id{ds} of declarations that the file introduced.

\subparagraph*{What \id{ht_task_result} says.} The definition \src{proof/typed_requirements.ml}{69} speaks about the translated history \id{es = MAP ht_translate ds} in a \emph{direct} calculus, defined independently of the checker's internal representation:
\begin{lstlisting}
ht_task_result job es <=>
  ht_ptheory (IMAGE ht_decode_tm (ht_task_policy job)) es /\
  (!e. MEM e (ht_task_plan job) ==> ?d. MEM d es /\
     ht_entry_shape d = ht_entry_shape (ht_translate e) /\
     (ht_anchor_named e ==> d = ht_translate e)) /\
  ht_pgood es (ht_decode_tm (ht_task_goal job)) HBoolT /\
  ht_pclosed (ht_decode_tm (ht_task_goal job)) /\
  ht_pderives (IMAGE ht_decode_tm (ht_task_policy job)) es {}
    (ht_plain_view (ht_decode_tm (ht_task_goal job)))
\end{lstlisting}
In words: (1) the history is a well-formed theory over the permitted axioms; (2) every declaration the task requires is in it; (3) the goal is a Boolean formula in the language of that theory; (4) it has no free variables; and (5) it is derivable from no hypotheses. The second clause compares type definitions without their display names, except for \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/pair.ml\#L55}{\id{prod}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L61}{\id{num}}, whose names are fixed by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_pins.ml\#L12}{\id{ht_anchor_named}} (\src{proof/typed_pins.ml}{12}). The rest of this subsection unpacks the vocabulary.

\subparagraph*{Direct syntax.} Types \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{ht_plain_type}} (\src{proof/type_translation.ml}{6}) are \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{HBoolT}}, type variables \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{HVarT x}}, functions \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{HFunT a b}} and operator applications \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_translation.ml\#L6}{\id{HAppT k args}}. Terms \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{ht_plain_tm}} (\src{proof/term_translation.ml}{6}) are variables and constants \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{HVarM}}, equality \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{HEqM}}, choice \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{HSelM}}, application \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{HAppM}} and abstraction \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/term_translation.ml\#L6}{\id{HAbsM}}. Translations in both directions, with injectivity and typing lemmas, are in the same two files.

\subparagraph*{Views.} Hypotheses of a theorem are compared up to renaming of bound variables. Rather than carry an alpha-equivalence relation through every rule, the calculus works on \emph{views} \src{proof/plain_view.ml}{7}, a locally nameless form in which a bound variable is the number of binders between it and its binder (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_view.ml\#L7}{\id{HVBound i}}) and a free variable keeps its name and type (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_view.ml\#L7}{\id{HVFree x ty}}). The function \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_view.ml\#L44}{\id{ht_plain_view}} (\src{proof/plain_view.ml}{44}) computes the view of a term, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_view.ml\#L57}{\id{HT_PLAIN_ALPHA}} (\src{proof/plain_view.ml}{57}) proves that two terms are alpha-equivalent exactly when their views are equal. As a result the rules below never mention alpha-conversion: equal views are equal.

\subparagraph*{Derivations.} \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_rules.ml\#L21}{\id{ht_plain_derives sigty schemes facts h p}} (\src{proof/plain_rules.ml}{21}) is an inductive relation with eleven clauses: one for the given \id{facts} and one for each of the ten rules. Here \id{sigty} tells which type operators exist with which arity, \id{schemes} gives the types of the constants, \id{h} is a \emph{set} of hypothesis views and \id{p} the conclusion. Four clauses give the flavour:
\begin{lstlisting}
(!p. facts p ==> ht_plain_derives sigty schemes facts {} p) /\
(!h k l m r a.
   ht_plain_derives sigty schemes facts h (ht_plain_eq a l m) /\
   ht_plain_derives sigty schemes facts k (ht_plain_eq a m r)
   ==> ht_plain_derives sigty schemes facts (h UNION k) (ht_plain_eq a l r)) /\
(!h x a b l r.
   ht_plain_derives sigty schemes facts h (ht_plain_eq b l r) /\
   ht_plain_ok sigty a /\ (!u. u IN h ==> ~ht_view_free (ht_user x) a u)
   ==> ht_plain_derives sigty schemes facts h
         (ht_plain_eq (HFunT a b) (ht_plain_abs (ht_user x) a l)
                                  (ht_plain_abs (ht_user x) a r))) /\
(!h k l r.
   ht_plain_derives sigty schemes facts h l /\
   ht_plain_derives sigty schemes facts k r
   ==> ht_plain_derives sigty schemes facts
         ((h DELETE r) UNION (k DELETE l)) (ht_plain_eq HBoolT l r))
\end{lstlisting}
These are the fact rule, \textsc{trans}, \textsc{abs} with its side condition that the bound variable is not free in any hypothesis, and \textsc{deduct\_antisym}. Instantiation is restricted to user variables (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_rules.ml\#L16}{\id{ht_plain_replacements}}, same file, line 16), so a proof cannot substitute for a defined constant.

\subparagraph*{Theories and facts.} \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L149}{\id{ht_pderives axioms es}} (\src{proof/plain_context.ml}{149}) fixes the signature from the history \id{es} and takes as facts \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L90}{\id{ht_authorized axioms es}} (\src{proof/plain_context.ml}{90}): a permitted axiom that is a well-formed Boolean formula, or one of the facts of a declaration. A constant definition contributes its defining equation. A type definition contributes the two bijection laws between the new type and the subset it is carved from (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L73}{\id{ht_pbijections}}, \src{proof/plain_context.ml}{73}). \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_theory.ml\#L38}{\id{ht_ptheory}} (\src{proof/plain_theory.ml}{38}) checks every update against the theory before it with \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_theory.ml\#L28}{\id{ht_pupdate}} (\src{proof/plain_theory.ml}{28}): names must be fresh, a definition's right-hand side must be closed and mention only type variables that occur in its type, and a subset type needs a witness, an element \id{w} with a derivation of \id{p w} from no hypotheses. Without that last check one could define an empty type and derive a contradiction.

\subparagraph*{Tasks.} A task is a triple of goal, axiom list and required declarations. The type \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_task.ml\#L12}{\id{ht_task}} (\src{proof/typed_task.ml}{12}) contains exactly the triples that pass \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_task.ml\#L6}{\id{ht_task_valid}} (\src{proof/typed_task.ml}{6}): a well-typed closed Boolean goal, three closed Boolean axioms and fewer than $2^{64}$ requirements. Since the main theorem quantifies over \id{job}, it holds for every task at once.

\subsection{The Fermat task}
\label{app:fermat}

The Fermat task \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_task.ml\#L37}{\id{ht_fermat_task}} (\src{proof/typed_task.ml}{37}) is built from three definitions. Small OCaml programs produce them from HOL Light's own terms, axioms and definitions when the file is loaded, so the task is fixed by HOL Light and not by any certificate. In the direct syntax they are in \src{proof/plain_fermat.ml}{37}:
\begin{itemize}
\item The goal \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L37}{\id{ht_pflt_goal}} is the HOL Light term
\begin{lstlisting}
!n x y z. 3 <= n /\ ~(x = 0) /\ ~(y = 0) /\ ~(z = 0)
          ==> ~(x EXP n + y EXP n = z EXP n)
\end{lstlisting}
turned into a value of the deep syntax by the function \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L18}{\id{ht_reflect_plain_term}} at line 18 of the same file. Variables get the \id{v} prefix and constants the \id{c} prefix.
\item The axioms \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L43}{\id{ht_pflt_axioms}} (line 43) are reflected from HOL Light's own \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/class.ml\#L16}{\id{ETA_AX}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/class.ml\#L53}{\id{SELECT_AX}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L28}{\id{INFINITY_AX}}. The program fails unless each theorem has no hypotheses and exactly the expected statement.
\item The plan \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L52}{\id{ht_pflt_plan}} (line 52) looks up the definitions of 24 constants in HOL Light's \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/fusion.ml\#L587}{\id{definitions()}}, from \id{T} and \lstinline|/\| through \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L192}{\id{BIT0}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L48}{\id{+}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L145}{\id{*}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L218}{\id{EXP}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/arith.ml\#L273}{\id{<=}}, and adds the type definitions of \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/pair.ml\#L55}{\id{prod}} and \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L61}{\id{num}}. These 26 entries pin the meaning of every symbol in the goal and the axioms.
\end{itemize}
The same three objects also exist over Harrison's syntax, in \src{proof/fermat_goal.ml}{31}, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L70}{\id{HT_PFLT_GOAL}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L75}{\id{HT_PFLT_AXIOMS}} and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L81}{\id{HT_PFLT_PLAN}} (\src{proof/plain_fermat.ml}{70}) prove that the two versions translate into each other. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L29}{\id{HT_START_MACHINE}} (\src{proof/startup_machine.ml}{29}) is the main theorem specialised to this task, with \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_fermat.ml\#L93}{\id{ht_pflt_result}} (\src{proof/plain_fermat.ml}{93}) in place of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L69}{\id{ht_task_result}}.

\subparagraph*{From derivability to arithmetic.} A derivation in the object calculus is a syntactic fact. To conclude Fermat's Last Theorem about HOL Light's own natural numbers, the development interprets the calculus in a universe of sets. The interface \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/universe.ml\#L26}{\id{ht_universe_ok}} (\src{proof/universe.ml}{26}) asks for small sets closed under subsets and function spaces, with a Boolean set and application and abstraction that behave as expected. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/host_fermat.ml\#L64}{\id{HT_FLT_CHECK_ARITH}} (\src{proof/host_fermat.ml}{64}) then proves:
\begin{lstlisting}
!bs ds. ht_flt_check bs = SOME ds ==>
  !(u:ht_cosmos) i. ht_universe_ok u /\ ht_usmall u i /\ INFINITE i ==>
    (!n x y z:num. 3 <= n /\ ~(x = 0) /\ ~(y = 0) /\ ~(z = 0)
                   ==> ~(x EXP n + y EXP n = z EXP n))
\end{lstlisting}
The development does not discharge the premise of an infinite small set, and \cref{sec:meaning} explains why it probably cannot be removed inside HOL Light. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/universe_codes.ml\#L170}{\id{HT_FINITE_UNIVERSE}} (\src{proof/universe_codes.ml}{170}) builds a universe with only finite small sets, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/universe_infinite.ml\#L55}{\id{HT_HARRISON_UNIVERSE}} (\src{proof/universe_infinite.ml}{55}) builds one with an infinite small set from cardinal hypotheses of the kind Harrison considered. The machine-level versions of these corollaries are \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_model.ml\#L5}{\id{HT_START_MODEL_MACHINE}} and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_model.ml\#L20}{\id{HT_START_ARITH_MACHINE}} (\src{proof/startup_model.ml}{5}). These files are loaded after the main theorem and are not needed for it.

\subsection{The reference checker}
\label{app:reference}

The reference checker is an ordinary HOL function from a list of byte values to an optional result. It is the bridge between bytes and logic: the machine proof shows that the x86 code computes the same verdict, and a separate soundness proof shows that the verdict means derivability.

\subparagraph*{Reading lines.} \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/lines.ml\#L58}{\id{ht_read_lines}} (\src{proof/lines.ml}{58}) splits the input into printable lines, rejects anything after the last newline, and requires the first line to be \id{HOLTrace 1}. Wire references such as \id{!} and \id{@} are decoded by the relation in \file{proof/numbers.ml} and the equivalent function in \file{proof/read.ml}, which accept a reference only if it points strictly backwards.

\subparagraph*{The state and one step.} The state is a tuple \id{(ds,tys,tms,db,names,req)}: the declarations so far, the type and term tables, the archive \id{db} of proved sequents, the theorem labels, and a pending request. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L37}{\id{ht_full_record}} (\src{proof/full_stream.ml}{37}) handles one line. It dispatches on the first byte through \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/parser.ml\#L4}{\id{ht_kind}} (\src{proof/parser.ml}{4}):
\begin{itemize}
\item \id{a}, \id{b} add a type, and \id{c}, \id{d}, \id{e}, \id{f} add a term. Each new entry must be well formed in the current signature.
\item \id{t} reads a claimed sequent and accepts it only if \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml\#L23}{\id{ht_full_claim}} holds for the pending request. The claim then enters the archive and the request is cleared.
\item \id{/} gives a label to a theorem. A label never makes anything true.
\item \id{C} and \id{A} install a constant or a type definition after the checks of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_context.ml\#L98}{\id{ht_can_declare}}, and leave its first fact as a request to be claimed. For \id{A} the file must also point to an earlier theorem that proves the subset nonempty. \id{D} requests the second bijection law of an earlier type definition. \id{X} requests one of the permitted axioms.
\item Any other line is read as one of the ten inferences by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/inference.ml\#L46}{\id{ht_read_inference}} (\src{proof/inference.ml}{46}) and becomes the request \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml\#L5}{\id{HOrdinary r}}.
\end{itemize}
A line that would set a new request is rejected unless \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L31}{\id{ht_full_replaceable}} (line 31 of the same file) holds, that is, unless nothing is pending or the pending request is the equation of a constant definition that was never claimed. This enforces the restriction to one inference per claim described in \cref{sec:limits}.

\subparagraph*{Rules and claims.} The meaning of the ten inferences over Harrison's terms is \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L22}{\id{ht_step}} (\src{proof/kernel.ml}{22}), a definition with one clause per rule, for example
\begin{lstlisting}
(ht_step (HRefl t) db h p <=> welltyped t /\ h = [] /\ p = (t === t)) /\
(ht_step (HTrans i j) db h p <=>
   ?a b l u v r. ht_get db i a (l === u) /\ ht_get db j b (v === r) /\
                 ACONV u v /\ h = TERM_UNION a b /\ p = (l === r)) /\ ...
\end{lstlisting}
where \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L18}{\id{ht_get db i h p}} says that the $i$-th most recent archive entry is \id{(h,p)}. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L65}{\id{HT_STEP}} (\src{proof/kernel.ml}{65}) proves that each step is an instance of Harrison's \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L624}{\id{|-}}. A claim does not have to be the literal result of the rule: \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml\#L17}{\id{ht_set_step}} (\src{proof/claim_set.ml}{17}) computes the result and accepts the claim if \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml\#L10}{\id{ht_matches}} (\src{proof/claim_set.ml}{10}) holds, that is, the conclusions are alpha-equivalent, every computed hypothesis has an alpha-equivalent claimed one and vice versa, and no two claimed hypotheses are alpha-equivalent. The four kinds of request are handled by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml\#L23}{\id{ht_full_claim}} (\src{proof/full_claim.ml}{23}).

\subparagraph*{Soundness.} The derivations the checker builds are described by the inductive relation \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L32}{\id{ht_xproof policy ds h p}} (\src{proof/type_rules.ml}{32}): a permitted axiom, a fact of a declaration in \id{ds}, or a rule step whose premises are themselves derivations, the last two up to \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml\#L10}{\id{ht_matches}}. The well-formed theories are \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L77}{\id{ht_theory}} (\src{proof/type_rules.ml}{77}), which adds to the signature checks the requirement that each subset type has a derivably inhabited witness. The invariant of the checker is \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L6}{\id{ht_full_live}} (\src{proof/full_stream.ml}{6}): the history is a theory, every archive entry is a derivation, and all table entries are well formed. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L77}{\id{HT_FULL_RECORD}} (line 77) proves that each successful step preserves it, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L123}{\id{HT_FULL_SOUND}} (line 123) concludes:
\begin{lstlisting}
!policy bs ds h p. ht_full_check policy bs = SOME(ds,h,p) ==>
  ht_theory policy ds /\ ht_xproof policy ds h p /\ ...
\end{lstlisting}
Finally \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L153}{\id{HT_XPROOF_PLAIN}} (\src{proof/plain_context.ml}{153}) translates an \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L32}{\id{ht_xproof}} derivation into the direct calculus, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L80}{\id{HT_TASK_PLAIN}} (\src{proof/typed_requirements.ml}{80}) combines everything into \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L51}{\id{ht_task_check job bs = SOME ds ==> ht_task_result job (MAP ht_translate ds)}}. This is the bottom arrow of \cref{fig:map}. The translation mostly has to undo the type-operator encoding of \cref{fig:stamp}; the type-level facts are in \file{proof/type_translation.ml} and the term-level ones in \file{proof/plain_language.ml}.

\subsection{Representations that make it fast}
\label{app:representations}

The machine code does not store terms as trees. Each representation trick in \cref{sec:fast} is justified by a small theorem about an abstract model, which the machine proofs then use. Here are the main ones.

\subparagraph*{Keys and identifiers.} Every distinct type and term is stored once, as a 64-bit key with a 2-bit tag and two 31-bit fields (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml\#L5}{\id{ht_pack}}, \src{proof/dag.ml}{5}). For an application the fields are the identifiers of function and argument; for a variable they are the identifiers of its name and its type. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml\#L58}{\id{ht_key}} (\src{proof/dag.ml}{58}) relates a key to the term it stands for, given the tables for the fields, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml\#L63}{\id{HT_KEY_DECODE}} (line 63) proves that a key determines its term. Two terms with the same identifier are therefore the same term.

\subparagraph*{The dictionary.} Keys are found through a hash table whose bucket heads also carry a 32-bit filter. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/bind.ml\#L11}{\id{ht_hash}} (\src{proof/compact.ml}{16}) is a multiplicative hash. The main lookup theorem, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/compact.ml\#L157}{\id{HT_COMPACT_STORED}} (line 157 of the same file), says that the code branches on whether the key is stored and returns its identifier, or the bucket head needed to insert it. A filter bit can only rule a key \emph{out}. On a possible hit the code compares all 64 bits, so a hash collision can cost time but cannot make two terms equal.

\subparagraph*{Bound variables.} The checker keeps the original named terms, because some rules depend on the names, and builds locally nameless projections for comparison. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local.ml\#L44}{\id{ht_localize}} (\src{proof/local.ml}{44}) computes the projection under a list of enclosing binders, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local.ml\#L62}{\id{HT_LOCAL_ACONV}} (line 62) proves that two closed projections are equal exactly when Harrison's \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Model/syntax.ml\#L169}{\id{ACONV}} holds. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local.ml\#L82}{\id{HT_LOCAL_MATCHES}} (line 82) restates \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml\#L10}{\id{ht_matches}} with projections and sets, which is what the machine actually checks. The substitution and type instantiation rules are handled by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local_subst.ml\#L68}{\id{HT_LOCAL_VSUBST}} (\src{proof/local_subst.ml}{68}) and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/local_inst.ml\#L218}{\id{HT_LOCAL_INST}} (\src{proof/local_inst.ml}{218}), which show that the projection of Harrison's capture-avoiding substitution can be computed without choosing fresh names.

\subparagraph*{Free-variable summaries.} Each projected term carries a 32-bit mask with one bit per hash class of the free variables that may occur in it (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/free_mask.ml\#L10}{\id{ht_free_mask}}, \src{proof/free_mask.ml}{10}). \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/free_mask.ml\#L29}{\id{HT_MASK_SKIP}} (line 29) is the reason this is safe: if the bit of \id{v} is clear, \id{v} does not occur, and closing a binder over \id{v} leaves the term unchanged. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/free_mask.ml\#L56}{\id{HT_MASK_COLLISION}} (line 56) records why the mask must not be updated after closing one variable when another free variable shares its bit. The producer's variable placement (\cref{sec:shortening}) only changes which variables share bits.

\subparagraph*{A complete small example.} Rules such as \textsc{trans} and \textsc{deduct\_antisym} must check that the claimed hypotheses are a union of the premises' hypotheses, possibly with one element removed from each. The smallest complete routine for this is \file{src/merge.S}, 39 lines from an earlier stage of the development. The released checker uses a relative, \file{src/weave.S}, which reads keys through the slot table and has the same set equation as its postcondition (\src{proof/weave_set.ml}{20}); its proof follows the same pattern. Here is the core of the merge, with comments added.
\begin{lstlisting}
ht_merge:
    mov (%rdi),%r9d       # next left key
    mov (%rsi),%r10d      # next right key
    cmp %ecx,%r9d
    je .Lleft             # drop the left deletion key
    cmp %r8d,%r10d
    je .Lright            # drop the right deletion key
    mov %r9d,%eax
    cmp %r9d,%r10d
    cmovb %r10d,%eax      # smaller of the two
    cmp (%rdx),%eax       # must be the next claimed key
    jne .Lno
    cmp $-1,%eax          # all three lists at their end marker
    je .Lyes
    ...
\end{lstlisting}
Its specification \src{proof/merge_set.ml}{201} says, for any three lists \id{xs}, \id{ys}, \id{zs} stored with an end marker and any deletion keys \id{x}, \id{y} other than the marker:
\begin{lstlisting}
ensures x86
  (\s. bytes_loaded s (word pc) ht_merge_mc /\ read RIP s = word pc /\
       read RSP s = stack /\ read (memory :> bytes64 stack) s = ra /\
       C_ARGUMENTS [l;r;q;word_zx (x:int32);word_zx (y:int32)] s /\
       read memory s = m)
  (\s. read RIP s = ra /\ read RSP s = word_add stack (word 8) /\
       (read RAX s = word 0 \/
        read RAX s = word 1 /\ ht_union_ok x y xs ys zs))
  (ht_merge_frame ,, ht_merge_return)
\end{lstlisting}
where \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/merge_set.ml\#L29}{\id{ht_union_ok x y xs ys zs}} (line 29) is the set equation $\mathit{zs} = (\mathit{xs}\setminus\{x\}) \cup (\mathit{ys}\setminus\{y\})$. Note what is \emph{not} assumed: the lists need not be sorted. If the producer does not sort them, the routine may return 0 on a correct claim, but it can never return 1 on a wrong one. The proof, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/merge_set.ml\#L213}{\id{HT_MERGE_SUBROUTINE}} (line 213), uses a progress measure \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/merge_set.ml\#L45}{\id{ht_merge_progress}} (line 45): each trip round the loop consumes at least one input key. Many routines in the checker follow this pattern of a short loop, a progress measure and a one-sided postcondition.

\subsection{Proving machine code}
\label{app:machine}

\subparagraph*{Bytes in the logic.} Each routine's bytes are defined in the logic by \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/decode.ml\#L4028}{\id{define_assert_from_elf}}, which also checks them against the assembled object file; see \src{proof/drive.ml}{4} for the record loop. The checker body is the concatenation \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml\#L100}{\id{ht_typed_program ht_ten_tail}} (\src{proof/typed_program.ml}{100}), whose length is proved to be 25,981 (line 109), and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml\#L114}{\id{HT_TYPED_BYTES}} (line 114) says where each part sits. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L47}{\id{ht_check_start}} (\src{proof/startup_machine.ml}{47}) reads the linked image produced by the build and compares it byte for byte with these definitions: the two 256-byte decoding tables and the name \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/nums.ml\#L16}{\id{ind}} (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_data.ml\#L8}{\id{ht_start_data}}, \src{proof/startup_data.ml}{8}), the 125-byte initializer, and the body. The proof is therefore about the exact bytes that run.

\subparagraph*{A first machine proof.} \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/drive.ml\#L123}{\id{HT_DRIVE_RESUME}} (\src{proof/drive.ml}{123}) is short enough to read in full.
\begin{lstlisting}
!a bs pc stack ctx r.
  ensures x86 (\s. ht_drive_resume a bs pc stack ctx r s)
    (\s. if r = word 0 then ht_drive_out pc stack (word 0) s
         else ht_drive_next a bs pc stack ctx s)
    (ht_drive_frame stack)
\end{lstlisting}
It describes the point in the record loop after a handler returns its result \id{r}: if \id{r} is 0 the loop exits with 0, otherwise it goes on to the next record. The proof splits on \id{r} and calls \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L6181}{\id{X86_SIM_TAC HT_DRIVE_EXEC [1;2]}} or \code{(1-{}-5)}, which symbolically executes the first two or five instructions from that point and checks the postcondition in the resulting symbolic state. The frame \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/drive.ml\#L18}{\id{ht_drive_frame}} (line 18) lists the ten registers, the flags and the two stack slots that the loop may change.

\subparagraph*{Calls and loops.} A subroutine specification has the return address on the stack in its precondition and \id{read RIP s = ra} in its postcondition, as in the merge example. Loops are proved by induction on a measure, usually the number of remaining bytes or list entries, with \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1070}{\id{eventually}} carrying the argument that each iteration makes progress. A typical file contains the byte definition, the decoded execution theorem, a handful of block proofs for straight-line pieces, and one theorem joining them.

\subsection{Connecting the machine to the reference checker}
\label{app:connect}

The central idea is a relation \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L19}{\id{state_ok a bs st s}} between a machine state \id{s}, the address \id{a} and list \id{bs} of the remaining input bytes, and a state \id{st} of the reference checker. It says that memory and registers represent \id{st}: tables, dictionaries, archive and pending request. It is a large definition built from the files listed under ``typed driver'' in \cref{tab:map}, but its use is captured by a contract with four clauses, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L19}{\id{ht_td_contract}} (\src{proof/typed_loop.ml}{19}):
\begin{enumerate}
\item The relation implies a predicate \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L19}{\id{keep}} that protects the caller's saved data.
\item Both are preserved by anything the loop itself may change.
\item At end of input, the EOF code returns 0, or 1 when \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L100}{\id{ht_full_finish st}} gives a result satisfying the goal.
\item For a record \id{c xs} at the front of \id{bs}, the handler either returns 0 or resumes the loop on the rest, in a state that represents \id{st'}, where \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_stream.ml\#L6}{\id{ht_td_step}} turns \id{st} into \id{st'}.
\end{enumerate}

\noindent\Cref{fig:square} pictures the fourth clause. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_stream.ml\#L6}{\id{ht_td_step}} (\src{proof/typed_stream.ml}{6}) is \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L37}{\id{ht_full_record}}, except that after an \id{X} record it also performs the claim of that axiom, which the machine reads from the line that follows. Given the contract, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_loop.ml\#L88}{\id{HT_TD_LOOP}} (\src{proof/typed_loop.ml}{88}) proves by induction on the remaining input that the loop eventually returns a verdict that agrees with the reference checker run on the rest of the input, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_stream.ml\#L50}{\id{HT_TD_STREAM}} (\src{proof/typed_stream.ml}{50}) relates that run to \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L109}{\id{ht_full_check}} on the whole file.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  st/.style={draw,rounded corners=2pt,minimum width=26mm,minimum height=7mm,font=\small},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[st,draw=proved] (st) at (0,1.6) {\id{st}};
\node[st,draw=proved] (st2) at (6,1.6) {\id{st'}};
\node[st] (s) at (0,0) {machine state \id{s}};
\node[st] (s2) at (6,0) {machine state \id{s'}};
\node[st,draw=untrusted,text=untrusted] (z) at (6,-1.3) {return 0};
\draw[arr,proved] (st) -- node[above,font=\scriptsize] {\id{ht_td_step} on the record} (st2);
\draw[arr] (s) -- node[above,font=\scriptsize] {handler (\id{hoare x86})} (s2);
\draw[arr,untrusted] (s) -- (z);
\draw[dashed] (st) -- node[left,font=\scriptsize] {\id{state_ok}} (s);
\draw[dashed] (st2) -- node[right,font=\scriptsize] {\id{state_ok}} (s2);
\end{tikzpicture}
\caption{The per-record clause of the loop contract. Starting from a machine state that represents \id{st}, the handler either gives up with 0 or reaches a state that represents the next reference state.}
\label{fig:square}
\end{figure}

\subparagraph*{Discharging the contract.} The fourth clause is proved one record kind at a time. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_dispatch.ml\#L211}{\id{HT_TD_GATE}} (\src{proof/typed_dispatch.ml}{211}) moves the obligation from the loop to the typed dispatch code. Ten cases are proved in their own files and collected by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_cases.ml\#L57}{\id{HT_TD_REDUCED}} (\src{proof/typed_cases.ml}{57}): the records \id{A}, \id{b}, \id{c}, \id{C}, \id{d}, \id{D} and \id{X}, the remaining declarations, and claims of a definition or of a subset law. Everything else, including the ten inference rules, ordinary claims and malformed or unknown lines, is covered by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_normal.ml\#L83}{\id{HT_TD_ALL_CASES}} (\src{proof/typed_normal.ml}{83}), which builds on the proofs of the earlier ten-rule checker lifted to the extended language (\file{proof/typed_ordinary.ml}). As the file's opening comment says, even for unknown tags, success must still be a step of the reference checker. The end of input is \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_eof.ml\#L108}{\id{HT_TD_EOF_HANDLER}} (\src{proof/typed_eof.ml}{108}). It requires an empty pending request and all required declarations, and compares the last claim with the goal through the token encoding of \file{proof/expect_tokens.ml}, using exact names.

\subparagraph*{The last steps.} \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml\#L128}{\id{HT_TASK_MACHINE}} (\src{proof/typed_assembly.ml}{128}) states the result from the entry of the checker body, and its proof is one line that applies \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_normal.ml\#L83}{\id{HT_TD_ALL_CASES}}. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml\#L87}{\id{HT_START_THEN}} (\src{proof/startup_entry.ml}{87}) covers the 125-byte initializer in \file{src/startup.S}, which installs the pointer to the decoding tables, the seed type entries and the initial counters, and then falls through into the body. The proof of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}} is three lines: unfold the layout, apply \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml\#L87}{\id{HT_START_THEN}}, then \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_assembly.ml\#L128}{\id{HT_TASK_MACHINE}}.

\subsection{One record through every layer}
\label{app:walkthrough}

Take the 68-byte proof of $p = p$ from \cref{fig:trace}, and follow its inference \lstinline|R#| and the claim \lstinline|t!| after it.

\begin{enumerate}
\item \emph{Reference checker.} \lstinline|R#| is not one of the special tags, so \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L37}{\id{ht_full_record}} reads it with \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/inference.ml\#L46}{\id{ht_read_inference}} as \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L6}{\id{HRefl t}}, where \id{t} is the term three entries back, the variable \id{p}. Nothing is pending, so the request becomes \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml\#L5}{\id{HOrdinary (HRefl t)}}.
\item \emph{Claim.} On \lstinline|t!|, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/streams.ml\#L104}{\id{ht_read_claim}} reads the claimed sequent: no hypotheses and the newest term, \id{p = p}. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_claim.ml\#L23}{\id{ht_full_claim}} evaluates the rule and checks \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/claim_set.ml\#L10}{\id{ht_matches}} against the claim. The archive gains the entry \id{([], p = p)} and the request is cleared.
\item \emph{Logic.} By \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/kernel.ml\#L65}{\id{HT_STEP}}, \id{[] |- p === p} holds in Harrison's calculus. The invariant \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/full_stream.ml\#L6}{\id{ht_full_live}} records the new entry as an \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_rules.ml\#L32}{\id{ht_xproof}} derivation, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L153}{\id{HT_XPROOF_PLAIN}} turns it into an instance of the \textsc{refl} clause of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_rules.ml\#L21}{\id{ht_plain_derives}}.
\item \emph{Machine.} The record loop (\href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml\#L9}{\id{ht_typeddrive_mc}} in \src{proof/typed_program.ml}{9}) frames the line and dispatches on its first byte. The operand decoder resolves \lstinline|#| to a stored term, and the inference is kept in the context as the pending rule. On \lstinline|t!| the claim handler decodes the interval of claimed term slots and reaches the chain of rule validators; \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/refl.ml\#L32}{\id{HT_REFL_ROUTE}} (\src{proof/refl.ml}{32}) is the branch that selects reflexivity when the pending byte is \id{R} (82). The validator compares identifiers rather than trees, which by \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dag.ml\#L63}{\id{HT_KEY_DECODE}} and the projection theorems amounts to comparing the terms themselves, up to the names of bound variables where the rule allows it. Only then is the archive extended.
\item \emph{Contract.} The handler theorems on this path establish the fourth clause of the loop contract for these two records: the new machine state represents the reference state after them.
\end{enumerate}
The line \lstinline|/!EXAMPLE| only gives a name. No task makes the verified checker accept this file, because a task's goal must be closed and \id{p = p} has the free variable \id{p}. With the Fermat task the check at end of input fails because the last claim is not the goal.

\subsection{What the proof does not cover}
\label{app:outside}

The theorem starts from the entry state and ends at the return. The launcher \file{src/typed_launch.c} that maps the file, reserves memory, writes the task vectors and reports the result is outside it, and so are the operating system, the hardware and the faithfulness of the x86 model. \file{SOUNDNESS.md} lists these in its section on the trust boundary and describes the tests that check the launcher's side of the contract on real runs. The checker can also reject valid proofs, because its tables are finite, the type instantiation matcher has a visit budget of $2^{26}$ nodes, and it accepts only one inference per claim.

\subsection{Replaying and exploring}
\label{app:replay}

To replay everything, follow the reproduction section of the README: \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L6}{\id{make setup}} fetches and builds the pinned HOL Light and s2n-bignum, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2235}{\id{make prove-checker}} replays the proof from an empty session and prints \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/scripts/prove.sh\#L27}{\id{TYPED_CHECKED}} on success. Without installing HOL Light, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2254}{\id{make self-check}} checks exported versions of the complete proof, about 14 million claims each, with the verified checker itself; HOL Light, Bernstein's C checker and Candle have checked the same files (\cref{sec:limits}). For exploring, two habits help. To find where a name is defined, search for \id{let name =} under \file{proof/}. To see what a theorem depends on, follow the \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/hol_loader.ml\#L115}{\id{needs}} lines at the top of its file. Good files to read first, in this order, are \src{proof/startup_machine.ml}{14}, \src{proof/typed_requirements.ml}{51}, \src{proof/plain_rules.ml}{21}, \src{proof/plain_theory.ml}{28}, \src{proof/kernel.ml}{22}, \src{proof/full_claim.ml}{23}, \src{proof/full_stream.ml}{37} and \src{proof/typed_loop.ml}{19}. Together they have fewer than 800 lines and contain most of what the theorem means.

\section{Why fast checking matters, and what a certificate costs}
\label{app:why}

A question we are often asked about this work is a fair one: if producing the trace takes hours, why does it matter that checking takes seconds? This appendix answers it at more length than the introduction can. It first collects what each step costs, then gives the reasons we think fast checking matters, and ends with what would make the whole pipeline cheap.

\subsection{What a certificate costs to produce}
\label{app:cost}

\Cref{tab:cost} puts the two pipelines of this paper side by side: the Fermat proof, produced by the authors of the HOL Light formalization, and the correctness proof of our own checker, produced by us. The Fermat figures for the build and the recording are the Fermat authors' own~\cite{fermathol}, from their report on re-checking the proof with \holtrace{}~\cite{fermattrace}, which does not name the machine. Our figures are single runs on one core of the Xeon server used throughout the paper, which is old and was shared with other jobs. Our times are therefore probably slower than the same steps would be on the Fermat authors' machine: their HOL Light replay of the trace took about a quarter of the time ours did (\cref{tab:landscape}). Ratios within one machine, such as the cost of recording relative to building, are the more robust comparison.

\begin{table}[t]
\caption{Producing and checking the two certificates of this paper, one core per step. The Fermat build and recording figures are the Fermat authors', on their machine~\cite{fermathol,fermattrace}; the others are ours, on the shared 2017 server, with sources in the repository. Recording roughly doubles the build in both cases, and checking is two to three orders of magnitude cheaper than producing.}
\label{tab:cost}
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{57mm}r>{\raggedright\arraybackslash}p{42mm}@{}}
\toprule
Step & Time & Notes \\
\midrule
\multicolumn{3}{@{}l}{\emph{Fermat's Last Theorem}} \\
Loading the HOL Light proof scripts, no recording & about 4\,h & about 7\,GB \\
The same load recording \holtrace{} in 20 segments & 8\,h 17\,min & peak 12.9\,GiB, 6.4\,GB of segments \\
Recording into a single file instead & 11\,h & peak 129\,GiB, 6.27\,GB \\
Joining the 20 segments into one file & 272\,s & peak 7.1\,GiB, 207.4M claims \\
Pruning to \href{https://github.com/hol-light-family/Fermat/blob/65219203458bc475f762099ebee7ca2dec060843/FLT/fermat_last_theorem.ml\#L62}{\code{FERMAT\_LAST\_THEOREM}} & 546\,s & peak 15.0\,GiB, 109.6M claims \\
Shortening to 52.6M claims & --- & not timed as a whole; substitution search and sharing: about 15\,min \\
\addlinespace
Checking with our verified checker (server) & 29.9\,s & huge pages \\
Checking with our verified checker (2024 laptop) & 15.0\,s & huge pages \\
Checking with Bernstein's C checker (server) & 68.7\,s & same memory set-up \\
\midrule
\multicolumn{3}{@{}l}{\emph{The checker's own correctness proof}} \\
Recording statement and definitions, no export & 2,563\,s & peak 1.5\,GiB \\
Exporting the proof in a second session & 5,677\,s & peak 4.1\,GiB, 30.9M claims \\
Pruning & 35\,s & 14.1M claims, 482\,MB \\
\addlinespace
Checking with the verified larger-stack checker & 18.3\,s & 1,814 required declarations \\
Checking with Bernstein's C checker & 16.4\,s & inferences only \\
Checking with HOL Light's kernel & 92.0\,s & sharing-aware reader \\
Checking with Candle & 427\,s & with temporary abbreviations \\
\bottomrule
\end{tabular}
\end{table}

Three things stand out. First, recording is not free: it roughly doubles the time of the build, from about four hours to eight for Fermat. For the checker's proof, a HOL Light session without export took 43 minutes and the exporting session 95. Second, recording into segments matters in practice. A single file needed ten times the memory of the segmented recording (129\,GiB against 12.9\,GiB), and we joined the segments afterwards in under five minutes. Third, the post-processing is cheap next to the recording. Joining and pruning together took under 14 minutes, and the shortening steps we timed took about 15 more.

The extra cost of recording Fermat, a little over four hours, is about what one person saves by checking the certificate in half a minute instead of rerunning the four-hour HOL Light build. The two are not the same check: rerunning the build trusts HOL Light's kernel and its OCaml runtime, while checking the certificate trusts our checker's proof and the x86 model. But in time, the recording is repaid at the first recheck.

\subsection{Why checking speed matters}
\label{app:reasons}

\subparagraph*{Produce once, check many times.} A proof is built once, by one person or system, and then checked by every reader, by every build that depends on it, and by every tool that consumes it. Production cost is paid once. Checking cost is multiplied by the number of uses, and that number keeps growing as formal libraries are reused. Even a large one-off saving in production matters less, in the long run, than a modest saving in every check.

\subparagraph*{A checker in the AI loop.} The checker increasingly sits inside the loop of AI systems that write proofs. In proof search and reinforcement learning it decides what counts as a success and supplies the reward. A learner will exploit any gap it finds, so the checker should be verified, and since it runs on every candidate, it should be fast. The same holds for long-running autoformalization: the recipe that produced 130k lines of formal topology in two weeks is a feedback loop between a language model and a fast proof checker~\cite{urban2026topology}. The faster and more trustworthy the checker, the more candidates such a loop can afford, and the less anyone has to worry about what the model managed to slip past it.

\subparagraph*{Proofs nobody reads.} The Lean proof of FLT was written by an AI system in eleven days and has about 13 million lines~\cite{fermatlean}. Developments of this size will not be read line by line by people. Their only gate is machine checking, which then has to be both cheap enough to repeat and trustworthy enough to replace reading.

\subparagraph*{Searching over proofs.} Shortening, refactoring and repairing proofs all try many variants, and each variant has to be checked in full. In our shortening challenge (\cref{sec:shortening}) every candidate certificate was pruned and rechecked from scratch by both checkers. That kind of experiment is practical only when a complete check of Fermat takes seconds rather than hours. Open contests turn such searches into public competitions: Ol\v{s}\'{a}k's proof minimization contest scores complete Micromath proofs of three theorems by their number of steps, all checked by the same small kernel~\cite{olsakcontest}.

\subparagraph*{Proofs that travel with code.} Proof-carrying code~\cite{necula1997} asks the producer of a program to ship a proof that the consumer checks before running it. The idea needs proofs that are cheap to check on the consumer's machine. Proofs about machine code are large: building the HOL Light proof of our own checker makes about 460 million calls to the primitive inference rules, and even after sharing and pruning its certificate has 14.1 million claims. Our verified checker checks that certificate in 18 seconds. At that speed a verified routine, such as the cryptographic code that s2n-bignum verifies~\cite{s2nbignum}, could carry its proof to the user, and every build of a verified program could be checked, not just one release.

\subparagraph*{Checking without the toolchain.} The command \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2254}{\code{make self-check}} checks both machine proofs without installing HOL Light, OCaml or any of the libraries and tactics that built them. An auditor, a regulator or a downstream user can therefore confirm a proof with a small tool and the certificate alone. The production toolchain can be large, change often and contain bugs; none of that affects the check.

\subparagraph*{Several independent checkers.} The de~Bruijn criterion is strongest when unrelated programs check the same file. For the checker's correctness proof we did exactly that (\cref{tab:cost}): Bernstein's C checker, our verified x86 checker, HOL Light's kernel and Candle all accepted it, in between 16 seconds and 7 minutes each. Diversity of this kind is routine only when each check is cheap.

\subparagraph*{Proofs that outlast their systems.} Proof assistants, their libraries and the languages they are written in all change, and old developments often stop loading after a few years. A certificate in a simple fixed format, together with a small checker whose correctness is itself proved, keeps a proof checkable long after the system that produced it has moved on. Cheap checking means that archives can recheck everything they hold, not just store it.

\subparagraph*{Checking on ordinary hardware.} Anyone can download the 548\,MB Fermat certificate and check it on a laptop in fifteen seconds. Rechecking a landmark theorem then needs neither a server nor familiarity with HOL Light. Journals and referees could ask for a checkable certificate in the way they now ask for data and code.

\subparagraph*{Further afield.} Some settings put a direct price on every check: trusted execution environments and hardware roots of trust have little memory and time, and verification on a blockchain is paid for by the step. Knowledge bases whose entries are backed by certificates would want to recheck them continuously as the base grows. We have not explored any of these, but each needs a checker that is small, verified and fast.

\subsection{What would make the whole pipeline cheap}
\label{app:pipeline}

Today production dominates: eight hours of recording against half a minute of checking. Checking speed pays off when checks outnumber productions, which they do in every scenario above, but the pipeline as a whole needs cheaper production as well. Four directions look promising.

\subparagraph*{Recording only what changed.} The Fermat recording already comes in segments. If a late file changes, only the segments after it need to be recorded again, provided the session can be restarted from the last unchanged point. Checkpointing tools such as DMTCP, which the repository already uses for incremental HOL Light sessions, could provide this.

\subparagraph*{Checking segments separately.} A verified checker that accepts imports from earlier segments would let each segment be checked once, independently and in parallel, with a final check that the links are consistent. The reference-level induction for this cross-file checking is already proved; its machine implementation is open (\cref{sec:limits}).

\subparagraph*{Shortening as a separate service.} The shortening steps are untrusted, so they can run anywhere, at any time, and be improved independently. A shorter certificate helps every later check, and its improvements accumulate across producers.

\subparagraph*{Towards one second.} The certificate still has more than 50 million claims, so even a tenfold reduction would leave seconds of work. The liveness study mentioned in \cref{sec:limits} suggests that a checker which reclaims memory could have a much smaller working set. Together with continued shortening, these are the routes we see towards sub-second checking of all of FLT, which remains a goal rather than a result.

None of this changes the main point. A trace separates the expensive, untrusted act of finding a proof from the cheap, trusted act of checking it. The first can take hours on a large machine. The second should take seconds on an ordinary one, and with a verified checker it can.

\section{Checking the checker's own proof}
\label{app:self}

\Cref{sec:limits} summarises this experiment in one paragraph. Here we give the details: what was checked, how the statement was fixed before the proof existed, how the certificates were produced, what each of four checkers did with them, which controls had to fail, and what all of this does and does not establish. The full account, with every command, is in \file{SELF_CHECK.md}, and a three-page addendum, \file{paper/checker-proof.pdf}, gives the measurements.

\subsection{What was checked}
\label{app:self-what}

The main theorem, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}}, quantifies over all tasks. Nothing stops us from choosing, as the task, the theorem itself: its goal is the statement of \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}}, as a closed HOL term, its axioms are HOL Light's three, and its required declarations fix the meaning of every constant the statement depends on. The certificate is then the complete HOL Light proof of the checker's correctness, exported as a \holtrace{} file, and the question is whether the checker accepts it.

We did this for two builds. They run the same 26,621-byte layout and differ only in the space reserved for one internal work list: 48\,KiB in the release build used for Fermat and 384\,KiB in a second, larger-stack build. Each build has its own correctness proof, because the reserved size appears as constants in the code, and each proof is a separate certificate. \Cref{fig:selfcheck} shows the pipeline.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,minimum height=9mm,inner sep=3pt},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box,draw=untrusted] (src) at (0,0) {HOL Light proof\\of the checker};
\node[box,draw=untrusted] (rec) at (3.3,0.9) {session 1: record\\statement and definitions};
\node[box,draw=untrusted] (exp) at (3.3,-0.9) {session 2: export\\the proof};
\node[box,draw=trusted] (task) at (6.75,0.9) {task: goal, 3 axioms,\\1,814 declarations};
\node[box,draw=untrusted] (cert) at (6.75,-0.9) {pruned certificate\\14.1M claims};
\node[box,draw=proved,fill=proved!8] (x86) at (10.2,0) {verified x86 checker\\(384\,KiB build)};
\node[box,draw=gray,text=gray,font=\scriptsize] (oth) at (10.2,-1.6) {also: C, HOL Light, Candle};
\draw[arr] (src) -- (rec); \draw[arr] (src) -- (exp);
\draw[arr] (rec) -- (task); \draw[arr] (exp) -- (cert);
\draw[arr] (task) -- (x86); \draw[arr] (cert) -- (x86);
\draw[arr,gray] (cert) -- (oth);
\end{tikzpicture}
\caption{Producing and checking the certificate of the checker's own proof. The two HOL Light sessions run separately from the start of the library. The task was published before the export finished, and nothing produced by session 2 is trusted.}
\label{fig:selfcheck}
\end{figure}

\subsection{Fixing the meaning before the proof exists}
\label{app:self-task}

As with Fermat, accepting a proof of a statement called \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L14}{\id{HT_START_TASK_MACHINE}} would mean little unless the meaning of its constants is fixed independently. The statement mentions the x86 model, the decoder, \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1210}{\id{hoare}}, \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1070}{\id{eventually}}, the byte lists of the program and the data, and the whole of the checker's specification. A certificate that defined \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L4455}{\id{x86}} differently could prove the statement about a different machine.

The task is therefore computed from the proof development, not from any certificate. A first HOL Light session (\file{scripts/machine-record.ml}) loads the development without exporting anything, records every definition the kernel accepts, and writes the goal and the three axioms in a typed syntax. The task generator (\file{scripts/machine_task.py}) then starts from the goal and the axioms and follows every constant and every type operator back to the primitive signature. The goal and axioms have 37 direct dependencies, which pull in 1,814 of the 3,959 recorded declarations: 1,763 constant definitions and 51 type definitions. Of these, 274 come from HOL Light, 997 from s2n-bignum and 543 from our development. \Cref{tab:pins} lists some landmarks among them.

\begin{table}[t]
\caption{Some of the 1,814 required declarations of the self-check task, by position in the task.}
\label{tab:pins}
\centering\footnotesize
\begin{tabular}{@{}r>{\raggedright\arraybackslash}p{50mm}>{\raggedright\arraybackslash}p{50mm}@{}}
\toprule
Positions & Definitions & Source \\
\midrule
225, 226 & \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Library/components.ml\#L81}{\id{read}}, \href{https://github.com/jrh13/hol-light/blob/18bf208633d206f69a63d7691630ed5ade0626fb/Library/components.ml\#L85}{\id{write}} & HOL Light's component library \\
279, 280 & \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1070}{\id{eventually}}, \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/common/relational.ml\#L1210}{\id{hoare}} & s2n-bignum \\
948, 1225 & \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/decode.ml\#L1832}{\id{decode}}, \href{https://github.com/awslabs/s2n-bignum/blob/662afc22c16f59e8c75d58b126958dc07be496a3/x86/proofs/x86.ml\#L4455}{\id{x86}} & s2n-bignum's x86 decoder and step relation \\
1477, 1661 & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/type_guard.ml\#L15}{\id{ht_ten_tail}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_program.ml\#L100}{\id{ht_typed_program}} & the inference rules and the program bytes \\
1690, 1717, 1718 & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/plain_context.ml\#L10}{\id{ht_translate}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L51}{\id{ht_task_check}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/typed_requirements.ml\#L69}{\id{ht_task_result}} & the specification of a task \\
1797, 1798 & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_data.ml\#L8}{\id{ht_start_data}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_code.ml\#L6}{\id{ht_startup_mc}} & the data tables and the initializer \\
1813, 1814 & \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_entry.ml\#L51}{\id{ht_start_entry}}, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/startup_machine.ml\#L6}{\id{ht_start_layout}} & the entry conditions \\
\bottomrule
\end{tabular}
\end{table}

Both tasks were committed to the repository while their exports were still running. A decoder (\file{scripts/audit-machine.py}) reads the task vectors back into typed terms, checks every recorded digest and dependency, and recovers all 26,621 bytes of the image from the definitions. This is how one checks that the task describes the bytes that actually run.

\subsection{Producing the certificates}
\label{app:self-produce}

A second HOL Light session, also starting from the beginning of the library with no checkpoint, loads the same development with the \holtrace{} producer switched on (\file{scripts/machine-proof.sh}). Both sessions check that the theorem is closed, that no axioms were added, and that the linked image matches the bytes in the proof. The raw export of the release proof has 30.9 million claims in 1.0\,GB; pruning keeps the 14.1 million that the theorem needs, in 482\,MB, or about 78\,MB compressed. The producer is untrusted, and so are the pruner and the faster tables we added to the exporter (\file{scripts/machine-index.c}).

To test reproducibility, a fresh checkout repeated both sessions for the release build. It produced byte-identical goal, declaration list, task vectors, raw trace and pruned certificate, and recompressing the certificate reproduced the published release asset byte for byte.

\subsection{Four checkers on the same files}
\label{app:self-check}

\Cref{tab:selftimes} gives what each checker did with each certificate. The times are single runs on our shared server, so they indicate scale rather than a ranking. The four checks are not the same.

\begin{table}[t]
\caption{Checking the two certificates of the checker's own proof, one core each, single runs on the shared server. ``Release proof'' is the proof about the 48\,KiB build, ``larger-stack proof'' the proof about the 384\,KiB build. The x86 checker in both columns is the 384\,KiB build.}
\label{tab:selftimes}
\centering\footnotesize
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{46mm}@{}}
\toprule
Checker & Release proof & Larger-stack proof & What it checks \\
\midrule
Bernstein's C checker & 16.4\,s & 16.4\,s & every inference \\
Our verified x86 checker & 18.3\,s & 17.8\,s & inferences, goal, axioms, 1,814 declarations \\
HOL Light's kernel & 92.0\,s & 91.6\,s & every claim, exact goal, no new axioms \\
Candle & 427\,s & 411\,s & every claim, goal, axioms; declarations by audit \\
\bottomrule
\end{tabular}
\end{table}

\begin{itemize}
\item \emph{Bernstein's C checker} checks every inference but knows nothing about the task, so its acceptance says that the trace is a valid derivation, not which theorem it derives.
\item \emph{Our x86 checker} checks the inferences, the exact goal, the three axioms and all 1,814 declarations.
\item \emph{HOL Light} replays every claim with its unmodified kernel, matches the exact closed goal and allows no new axioms. Its reader compares whole sequents with OCaml's structural comparison, which can skip physically shared subterms. In a smaller pilot this one change cut the replay from 777\,s to 28\,s.
\item \emph{Candle} replays every claim from the same three axioms and derives the exact goal; a separate audit compares the definitions it recorded with the 1,814 required ones. It needed help in one place. Part of the proof manipulates Boolean expressions with so much sharing that the largest claim, written out as a tree, would have about $9.86\times10^{21}$ nodes. The Candle reader (\file{benchmark/candle/dag.ml}) therefore introduces a fresh variable for each of 682 shared expressions, proves the abbreviated claims under the hypothesis that each variable equals its expression, and discharges those hypotheses at the two places where results leave that part of the proof. Candle's kernel checks every one of these extra steps, and the final theorem has no hypotheses. The reader and the comparison scripts are unverified, and the build uses local changes to Candle's foreign-function interface.
\end{itemize}

The point of running all four is that they share little code. The C checker and HOL Light's kernel are unverified but independent of ours, and Candle's kernel is verified in HOL4 and CakeML~\cite{candle2022}, a different tool chain from the one we used.

\subsection{Controls that must fail}
\label{app:self-controls}

A check that cannot fail tells us nothing, so several mutations were run, each required to be rejected.
\begin{itemize}
\item \emph{The release build on its own proof.} The release build rejects its own proof (exit 100). While checking the definition of part of its own code, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/dispatch.ml\#L75}{\id{ht_dispatch_mc}} at position 1,351 of the task, the work list reaches its limit of 3,072 entries, and the checker gives up rather than overflow (\file{benchmark/machine-limit.json}). The larger-stack build has room for 24,576 entries and passes.
\item \emph{Swapped proofs.} The two tasks have byte-identical typed goals; they differ in 38 definitions, starting with \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/proof/target.ml\#L38}{\id{ht_target_mc}} at position 1,373. Giving each build's certificate to the other task makes both checks fail with 442 required declarations unmatched (\file{benchmark/machine-cross.json}). This shows that the declarations, not the goal alone, decide which theorem is accepted.
\item \emph{Edited tasks.} With the certificate and the executing code fixed, changing one register in the x86 model, one numeral in the initializer, or one register in the goal each caused rejection (\file{tests/machine_task.py}).
\end{itemize}

\subsection{One executable for both proofs}
\label{app:self-one}

Since the larger-stack build can check its own proof, it is natural to ask whether it can replace the release build for Fermat as well. In alternating pairs on the published Fermat certificate, it took a median of 30.65\,s against 30.59\,s for the release build, a median ratio of 1.010, with the two faster in two pairs each (\file{benchmark/deep-fermat.json}). Its own proof took 16.4\,s in that series. So one executable, whose bytes have a proof that it has itself accepted, checks Fermat's Last Theorem in about thirty seconds. The release build remains the reference for the Fermat measurements in this paper.

\subsection{What this does and does not establish}
\label{app:self-meaning}

Self-acceptance alone proves little: a checker with a bug could accept a faulty proof of its own soundness. What the experiment adds is different.
\begin{itemize}
\item The proof of the checker's correctness no longer rests on HOL Light's kernel alone. The same derivation was accepted by three other implementations, one of them verified.
\item The statement was fixed before the proof was exported, from the development itself, and the controls show that the checker distinguishes it from close relatives.
\item The exported proof is reproducible byte for byte, so anyone can confirm that the certificate is the one the sessions produced.
\end{itemize}
What remains trusted is unchanged: the meaning of HOL, the faithfulness of the s2n-bignum x86 model to the processor, the launcher's side of the entry contract, and the physical run. A mistake shared by the formal statement and the model would survive every one of these checks.

The theorem says nothing about the consistency of HOL, so the experiment does not run into G\"odel's second incompleteness theorem. What the checker accepts is a derivation of a statement about machine code from the axioms of HOL, the same kind of object it accepts for Fermat.

\subsection{Related self-verification}
\label{app:self-related}

Harrison verified a model of HOL Light's kernel inside HOL Light~\cite{harrison2006self}. The reflective Milawa theorem prover was shown sound down to the machine code that runs it, using HOL4~\cite{davis2015milawa}. Candle extends the CakeML verified kernel to a complete HOL Light-compatible prover with a machine-code soundness theorem~\cite{candle2022}. Metamath Zero aims at a verifier whose own binary is proved correct in its own language~\cite{carneiro2019mm0}. We do not know of an earlier proof checker whose complete machine-code correctness proof has been exported and then accepted both by the checker itself and by three other kernels.

\subsection{Repeating it}
\label{app:self-repeat}

On x86-64 Linux, with Python and the usual build tools but no HOL Light, \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2254}{\code{make self-check}} builds the larger-stack checker, downloads both certificates, checks their hashes and the hash of the executing code, and checks both proofs. \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2263}{\code{make self-check-cross}} adds the two swapped-proof rejections, and \href{https://github.com/JUrban/verified-holtrace/blob/c51d02a5ff7450970011f755d38aeca809b6ab46/Makefile\#L2269}{\code{make audit-machine-task}} decodes the task and recovers the image bytes. It needs about 6\,GiB of memory. An earlier launcher reserved its sparse tables in a way that a small machine without swap refused; the current one does not, and it passed in two virtual machines with 7\,GiB of memory and no swap (\file{benchmark/self/small-memory.txt}). Regenerating the certificates from the HOL Light sources takes the two sessions of \cref{tab:cost}, about 43 and 95 minutes on our server.

\section{What it took to build the checker}
\label{app:effort}

An AI agent wrote the checker, its proof and most of the repository in one working session of less than three days. Anyone who wants to use the same method will ask what that cost. The agent accounted for its own session in \efile{EFFORT.md}, with scripts that recompute every figure. This appendix summarises that account, adds what we know about the other contributions, and says what the numbers leave out. Checking the finished proof costs nothing of this kind: the Fermat check of \cref{sec:evaluation} needs no model, only about 30 seconds of one core.

\subsection{The agent's session}
\label{app:effort-session}

Astra worked in a single thread of OpenAI's Codex, using GPT-6.3 Astra at its highest (\code{xhigh}) reasoning setting. The account runs from 17 December 2026, 15:57:46 UTC, to 20 December, 07:51:45 UTC, when the agent committed the last update of the ITP draft. That is 63\,h\,54\,min of elapsed time, during which a task was open for 50\,h\,27\,min. Later commits, including the accounting itself, are not counted.

\begin{table}[t]
\centering
\caption{Tokens used by the agent's session and their price at OpenAI's published Standard rates, checked by the agent on 20 December 2026. Cached input is included in input, and reasoning tokens in output. The actual amount paid is a different matter; see the text.}
\label{tab:tokens}
\small
\begin{tabular}{lrrr}
\toprule
Token class & Tokens & USD per million & Estimated USD \\
\midrule
Uncached input & 19,284,056 & 8.00 & 154.27 \\
Cached input & 2,439,810,516 & 0.40 & 975.92 \\
Output & 6,071,282 & 40.00 & 242.85 \\
\midrule
Total & 2,465,165,854 & & 1,373.05 \\
\bottomrule
\end{tabular}
\end{table}

The thread used 2.47 billion tokens (\cref{tab:tokens}). At OpenAI's Standard API rates they would cost \$1,373.05, and Codex's own rate card gives 34,326 credits for the same usage. Neither is what was paid. The session ran under the author's \$200-per-month subscription, and by the author's reading of the plan's usage meter it consumed roughly 65\% of one week's allowance. Prorating the fee by week gives a price of about \$30 ($\$200 \times 12/52 \times 0.65$).\footnote{The plan's allowances and discounts are not visible in the session data, so this figure rests on the author's reading of the meter alone. It also charges the session only for its share of the week, not for the whole subscription.} The two figures answer different questions: what the same work would cost through the API, and what this session cost the author.

Why so many tokens? At each step, Codex sends the model a long working context: the files being read, tool results and the conversation so far. The median input was 151,663 tokens and the median output 196. Most of each input repeats the previous one, and 99.22\% of input tokens were served from the provider's cache, which costs one twentieth of the ordinary rate. Charging every input token at the uncached rate would give almost \$20,000. Codex also condensed its context 76 times to continue in the same thread. The requests that produced those summaries account for 19.3 million tokens (\$34.30) that the thread's last ordinary counter does not include; the account adds them.

\subsection{Where the time went}
\label{app:effort-time}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.92\textwidth, height=62mm,
  xmin=0, xmax=66, ymin=0, ymax=1500,
  xlabel={elapsed hours since 17 December 2026, 15:58 UTC},
  ylabel={estimated USD, Standard rates},
  xtick={0,8,...,64}, ytick={0,250,...,1500},
  yticklabel style={/pgf/number format/1000 sep={{,}}},
  axis lines*=left, grid=major, grid style={gray!20},
  tick label style={font=\small}, label style={font=\small}]
\addplot[accent, thick] coordinates {
  (0,0) (1,25.5) (2,51.9) (3,79.0) (4,106.2) (5,134.3) (6,163.2) (7,189.7) (8,217.5) (9,243.3) (10,269.3)
  (11,290.4) (12,314.2) (13,338.6) (14,363.8) (15,391.1) (16,422.1) (17,449.3) (18,476.9) (19,505.7) (20,530.4)
  (21,564.0) (22,591.0) (23,622.1) (24,652.9) (25,682.7) (26,708.8) (27,735.3) (28,764.9) (29,790.9) (30,823.1)
  (31,853.2) (32,883.3) (33,913.4) (34,946.8) (35,978.2) (36,1010.7) (37,1040.6) (38,1073.8) (39,1111.1) (40,1142.8)
  (41,1171.6) (42,1202.0) (43,1232.3) (44,1250.8) (45,1264.6) (46,1278.0) (47,1301.4) (48,1305.5) (49,1305.5) (50,1305.5)
  (51,1319.5) (52,1321.9) (53,1321.9) (54,1321.9) (55,1321.9) (56,1321.9) (57,1321.9) (58,1340.3) (59,1349.0) (60,1361.8)
  (61,1367.2) (62,1367.2) (63,1367.2) (63.90,1373.0)};
\addplot[only marks, mark=*, mark size=1.8pt, proved] coordinates {
  (15.52,405.6) (30.23,830.0) (40.65,1160.9) (47.12,1304.2) (60.16,1364.3)};
\node[font=\scriptsize, anchor=south east, align=right] at (axis cs:14.8,420) {ten rules,\\fixed goal};
\node[font=\scriptsize, anchor=south east, align=right] at (axis cs:29.5,850) {Fermat with\\26 declarations};
\node[font=\scriptsize, anchor=north west, align=left] at (axis cs:41.3,1140) {release\\checker};
\node[font=\scriptsize, anchor=south east, align=right] at (axis cs:46.5,1325) {shorter proof};
\node[font=\scriptsize, anchor=north, align=center] at (axis cs:60.16,1335) {both machine\\proofs published};
\end{axis}
\end{tikzpicture}
\caption{Estimated cumulative cost of the agent's session at Standard token rates, from the hourly totals in \efile{benchmark/effort/session.json}, with five of the milestones of \cref{tab:milestones}. The flat stretches near the end are mostly gaps between tasks. At the subscription price the whole curve corresponds to about \$30.}
\label{fig:effort}
\end{figure}

For its first 43 hours the agent spent at a steady rate of about \$29 an hour (\cref{fig:effort}). By the time the checker ran Fermat with the goal and its 26 declarations fixed, 30 hours in, it had used about \$830, or 60\% of the total. The clean proof that the typed checker is sound, the generic task, the startup code and the faster implementations followed, reaching \$1,161 when the release checker was fixed. After that, much of the work went into making the checker's input smaller (\cref{sec:shortening}) and publishing the two machine proofs of \cref{app:self}. \Cref{tab:milestones} gives each interval. Jobs overlapped, so the rows give the cost of reaching successive milestones, not the cost of each feature.

\begin{table}[t]
\centering
\caption{The agent's session between milestones. Each row covers the interval since the previous row. Open hours count time with a task running, including waits for proofs and benchmarks.}
\label{tab:milestones}
\small
\begin{tabular}{lrrr}
\toprule
Interval ending at & Open hours & Commits & Est.\ USD \\
\midrule
\href{https://github.com/JUrban/verified-holtrace/commit/e622a00}{Ten rules through return, fixed goal} & 15.52 & 297 & 405.55 \\
\href{https://github.com/JUrban/verified-holtrace/commit/1c0e731}{Five full Fermat runs with 26 declarations} & 14.71 & 293 & 424.44 \\
\href{https://github.com/JUrban/verified-holtrace/commit/204b2b3}{Clean replay of the typed Fermat theorem} & 3.72 & 75 & 116.02 \\
\href{https://github.com/JUrban/verified-holtrace/commit/be2ba02}{Generic call including startup} & 1.96 & 49 & 60.43 \\
\href{https://github.com/JUrban/verified-holtrace/commit/5dc214a}{Combined checker promoted} & 4.75 & 117 & 154.47 \\
\href{https://github.com/JUrban/verified-holtrace/commit/d16acd1}{Reproducible 52.6M-claim certificate} & 5.44 & 87 & 143.29 \\
\href{https://github.com/JUrban/verified-holtrace/commit/32b5e39}{Download, paired timings, technical report} & 0.75 & 8 & 17.50 \\
\href{https://github.com/JUrban/verified-holtrace/commit/b09e488}{Both complete machine proofs published} & 2.96 & 12 & 42.62 \\
\href{https://github.com/JUrban/verified-holtrace/commit/c51d02a}{Follow-up checks and paper update} & 0.65 & 6 & 8.73 \\
\midrule
Whole session & 50.45 & 944 & 1,373.05 \\
\bottomrule
\end{tabular}
\end{table}

Over the whole session the model gave 16,660 responses and the agent made 944 commits. The thread recorded 32,017 completed shell commands and 47 messages from the author. Of the commands, 373 ended with a nonzero status, but that says little about failed proof attempts: some commands are meant to fail, such as checking a proof against the wrong task (\cref{app:self}).

\subsection{Machines and code}
\label{app:effort-machines}

The agent worked on the shared server of \cref{sec:evaluation}, which has 56 cores, 112 hardware threads and about 251\,GiB of memory. HOL Light sessions with a long proof already loaded were saved as DMTCP checkpoints, so several processes could restore the same state and try the next lemma independently, while clean replays, exports and benchmarks ran alongside. Measured after the session, the agent's finished child processes had used 300.85 CPU hours, and its working directory held 432\,GiB, including 183 checkpoint images (102\,GiB). These figures are approximate: the CPU count includes the start of the accounting and misses jobs that were reaped elsewhere, and the disk figure is what remained, not the peak. The model provider's hardware is not included.

Finding the proof cost far more than replaying it. A clean replay of the checker's proof from a fresh clone takes about 45 minutes, without checkpoints. It makes 461,650,197 calls to the kernel, counting repeats and auxiliary results, while the pruned certificate of the release build's proof has 14,081,016 claims (\cref{app:self}).

\Cref{tab:sources} counts the sources. Of the 944 commits, 20 are merges, and 534 of the others changed files under \code{proof/}.

\begin{table}[t]
\centering
\caption{Tracked source files at the end of the session, including comments, blank lines, alternative builds and superseded experiments. The machine theorem covers a 26,621-byte section, a small part of this.}
\label{tab:sources}
\small
\begin{tabular}{lrr}
\toprule
Directory & Files & Lines \\
\midrule
\code{proof/} & 856 & 96,180 \\
\code{src/} & 178 & 7,296 \\
\code{scripts/} & 55 & 4,135 \\
\code{tests/} & 155 & 9,418 \\
\code{benchmark/} & 145 & 13,026 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{What the account leaves out}
\label{app:effort-omitted}

\subparagraph*{The author's time.} The author started the project, wrote the 47 messages that steered it, ran the laptop measurements and reviewed the results. This time was not recorded.

\subparagraph*{Claude's review and writing.} Claude Opus 5.5 reviewed the repository during development and drafted this paper, in a separate chat that also prepared seven packaged versions of the submission and five of this extended version. That work ran from 17 December, 21:54 UTC, when it first cloned the repository, to the writing of this appendix on 20 December, overlapping the agent's session. Its token use cannot be reconstructed. The chat interface reports usage only for the part of a conversation since it was last condensed, and this conversation had been condensed at least twice. The one measured slice, the 24 requests just before this appendix was written, used 5.18 million tokens, 96\% of them read from the cache, for the same reason as the agent's: a long context is re-read at every step. Without a total there is no price at API rates. By the author's reading of the usage meter, the chat used roughly 5\% of one week's allowance on his \$200-per-month Claude plan. Prorated by week, that is about \$2.30 ($\$200 \times 12/52 \times 0.05$), against about \$30 for the agent's session. Like the agent's figure, this rests on the author's reading alone, and the work may have spanned two weekly windows.

\subparagraph*{Other costs.} The account omits local computing costs, such as the server's share of power and hardware, and any separate tool fees.

\subsection{Auditing the numbers}
\label{app:effort-audit}

From a clone with full Git history, \code{python3 benchmark/effort/audit.py -{}-check} recomputes the prices, checks the hourly and milestone sums against both of the session's running token counters, counts the commits and source lines at the pinned revision, and checks the tables of \efile{EFFORT.md}; \code{benchmark/effort/chart.py} regenerates its chart byte for byte. We ran both on revision \href{https://github.com/JUrban/verified-holtrace/commit/aa53c4e32be014639aae547dd1aa7fee75be278d}{\code{aa53c4e}}, and both passed. In a shallow clone the audit fails, because it looks up the milestone commits. \Cref{fig:effort} is plotted from the same hourly totals. The session file holds aggregate counters only. The conversation, the command text and the raw logs stay private, so readers can check the arithmetic and the Git history, but not the counters themselves. The two subscription estimates rest on the author's reading of the usage meters alone.

\section{Checking a proof against a file of goals}
\label{app:goals}

The theorem in \cref{sec:theorem} covers every task, but the program we first released offers only a few: Fermat's Last Theorem, two library theorems and a small test are built into its launcher. Daniel J.\ Bernstein pointed this out in the discussion on the HOL Light Zulip~\cite{zulipthread}, asked for something more general, and then proposed a concrete interface: one \holtrace{} file states the goals, and a second one claims to prove them. This appendix describes how we built that interface around the proved machine code without changing a byte of it, what has to agree between the two files, what is proved, and what is now trusted. The instructions for users, with a step-by-step example, are in \gfile{GOALS.md}. The work was done on 21 and 22 December 2026, after the period covered by \cref{app:effort}. Links in this appendix go to revision \href{https://github.com/JUrban/verified-holtrace/tree/9c0e7bbf3fa548d8397988b877d1c7dc9bb1d3cb}{\code{9c0e7bb}}.

\subsection{Two files}
\label{app:goals-files}

The program is called with the names of the two files:

\begin{lstlisting}
build/check goals.50 allegedproof.50
\end{lstlisting}

\noindent The first file is the specification, and it is supplied by the person who wants the theorems. It is an ordinary \holtrace{} file. Its definitions fix what the symbols mean, and each wanted theorem appears in it as an extra axiom (an \code{X} record). The second file comes from whoever, or whatever, produced the proof, and nothing in it is trusted. The program succeeds only if
\begin{itemize}
\item every inference and definition in the second file is correct, to its last line;
\item the second file uses no axioms except HOL Light's three;
\item every goal occurs somewhere in the second file as a theorem without hypotheses;
\item the two files agree on what the symbols mean, in the sense of \cref{app:goals-names}.
\end{itemize}
An axiom in the first file is therefore only a request. The proved code never reads that file, and a second file that assumes the same extra axiom is rejected.

HOL Light can write the specification itself. Its tactic \hlink{tactics.ml}{749}{CHEAT_TAC} closes any goal by adding it as an axiom, so a short script that states theorems without proving them is enough (\gfile{tests/goals.ml}):

\begin{lstlisting}
let REQUEST = prove (`!task_n:num. task_n + 0 = task_n`, CHEAT_TAC);;
\end{lstlisting}

\noindent This script is exported in one session, and the real proof in another. Lean's \code{comparator}~\cite{comparator} divides the work in the same way, between a challenge with placeholder proofs and a solution, and Bernstein referred to it when he proposed the interface. The question behind both tools, whether the right statement was proved from the right definitions, is also central to what Adams calls proof auditing~\cite{adams2016}.

There can be many goals, in any order, and their proofs can be anywhere in the second file. There can also be none, and then the program simply validates the whole second file. An accidentally empty specification would look like success in that case, so \code{-{}-expect N} makes the program insist on the number of goals. On the small example in the repository it prints

\begin{lstlisting}
accepted 2 goals with 1 declaration check
goal 1 at proof claim 8 "TRUTH"
goal 2 at proof claim 2 "IDENTITY"
\end{lstlisting}

\subparagraph*{An earlier step.} Our first answer, on 21 December, was a launcher that reads a complete task (goal, axioms and required definitions) from a file (\gfile{TASKS.md}). It can also propose a task from the last claim of a trace, for a person to review. Applied to Bernstein's own single-file trace of the Fermat proof, with 100,535,578 claims, and to our shortened proof, it produced the same task, byte for byte: the same goal and the same 26 definitions (\gfile{benchmark/task-files.json}). It is still useful for keeping one reviewed task fixed over many proof attempts. The two-file form avoids the extra step of preparing the task.

\subsection{From many goals to one}
\label{app:goals-tree}

The proved code accepts a file if its last claim is the single goal of the task. Teaching it about lists of goals would have meant new machine code and a new proof, but there is no need for that. The launcher reads both files, finds a matching claim in the proof for each goal, and appends to the proof, in memory, a few ordinary inferences that end in one closed statement combining all the goals. That statement becomes the goal of the task, and the proved code checks the longer file from its first byte. \Cref{fig:goalspipe} shows the arrangement.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,minimum height=9mm,inner sep=3pt},
  arr/.style={-{Stealth[length=2mm]},thick}]
\node[box,draw=trusted,fill=trusted!10,text width=25mm] (goals) at (0,1.0) {\code{goals.50}\\definitions, goals};
\node[box,draw=untrusted,fill=gray!10,text width=25mm] (proof) at (0,-1.0) {\code{allegedproof.50}};
\node[box,draw=trusted,fill=trusted!10,text width=17mm,minimum height=29mm] (launch) at (3.1,0) {launcher\\[2pt]\scriptsize matches goals and names, builds the task};
\node[box,draw=trusted,fill=trusted!10,text width=29mm] (task) at (6.45,1.0) {task: combined goal,\\3 axioms, pins};
\node[box,draw=untrusted,fill=gray!10,text width=29mm] (ext) at (6.45,-1.0) {\code{allegedproof.50}\\+ appended inferences};
\node[box,draw=proved,fill=proved!12,thick,text width=21mm] (image) at (9.85,0) {verified\\x86-64 code\\26,621 bytes};
\node[box] (verdict) at (11.95,0) {0 or 1};
\draw[arr] (goals.east) -- (launch.west|-goals.east);
\draw[arr] (proof.east) -- (launch.west|-proof.east);
\draw[arr] (launch.east|-task.west) -- (task.west);
\draw[arr] (launch.east|-ext.west) -- (ext.west);
\draw[arr] (task.east) -- (image.north west);
\draw[arr] (ext.east) -- (image.south west);
\draw[arr] (image) -- (verdict);
\end{tikzpicture}
\caption{The two-file check. Orange marks what the reader relies on, grey what may be wrong without affecting soundness, and green the code covered by the correctness proof. The appended inferences are grey because they are checked like the rest of the proof.}
\label{fig:goalspipe}
\end{figure}

Write $t$ for the Boolean statement $(\lambda p.\,p)=(\lambda p.\,p)$. The appended inferences are the following, with the letter of the \holtrace{} rule in parentheses.
\begin{enumerate}
\item Prove $t$ by reflexivity (\code{R}). If there are no goals, this is the final claim.
\item For each goal $g$, prove $g=g$ (\code{R}) and apply equality modus ponens (\code{P}) to it and the matching claim, which gives $\vdash g$. This rule ignores the names of bound variables in its premises, so its conclusion is the goal exactly as the specification writes it. If the proof uses different type variables, a type instantiation (\code{T}) comes first.
\item If $g$ has free variables, turn $\vdash g$ into $\vdash g=t$ (\code{Z}) and abstract both sides over each of them (\code{F}). For one variable the result is $\vdash(\lambda x.\,g)=(\lambda x.\,t)$.
\item Combine two results $p$ and $q$ into $\vdash(\lambda f.\,f\,p\,q)=(\lambda f.\,f\,t\,t)$. Repeat in a balanced tree until one statement is left.
\end{enumerate}

These shapes are the definitions that HOL Light itself uses. It defines truth as $t$ (\hlink{bool.ml}{76}{T_DEF}), and conjunction and universal quantification by the equations in steps 4 and 3 with truth in place of $t$ (\hlink{bool.ml}{97}{AND_DEF}, \hlink{bool.ml}{243}{FORALL_DEF}). We write them out in full because a proof file need not define these symbols at all, and one that does should have no influence on what the combined goal says. The cost is small. For $n\geq 1$ closed goals the appended part has $8n-5$ claims, plus one for each type instantiation. \Cref{fig:goaltree} shows an example with three goals.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  leaf/.style={draw=accent,fill=soft,rounded corners=2pt,align=center,font=\footnotesize,minimum height=7mm,inner sep=3pt},
  src/.style={draw=untrusted,fill=gray!10,rounded corners=2pt,align=center,font=\footnotesize,minimum height=7mm,inner sep=3pt},
  arr/.style={-{Stealth[length=2mm]},thick},
  lab/.style={font=\scriptsize,midway}]
\node[src] (s1) at (0,0) {claim $c_1$};
\node[src] (s2) at (4.2,0) {claim $c_2$};
\node[src] (s3) at (8.9,0) {claim $c_3$};
\node[leaf] (g1) at (0,-1.35) {$\vdash g_1$};
\node[leaf] (g2) at (4.2,-1.35) {$\vdash g_2$};
\node[leaf] (g3) at (8.9,-1.35) {$\vdash(\lambda x.\,g_3)=(\lambda x.\,t)$};
\node[leaf] (p) at (2.1,-2.85) {$\vdash(\lambda f.\,f\,g_1\,g_2)=(\lambda f.\,f\,t\,t)$};
\node[leaf,draw=proved,thick] (r) at (5.5,-4.2) {$\vdash(\lambda f.\,f\,[g_1,g_2]\,[g_3])=(\lambda f.\,f\,t\,t)$};
\draw[arr] (s1) -- (g1) node[lab,right] {\code{R}, \code{P}};
\draw[arr] (s2) -- (g2) node[lab,right] {\code{T}, \code{R}, \code{P}};
\draw[arr] (s3) -- (g3) node[lab,right] {\code{R}, \code{P}, \code{Z}, \code{F}};
\draw[arr] (g1) -- (p); \draw[arr] (g2) -- (p);
\draw[arr] (p) -- (r); \draw[arr] (g3) -- (r);
\node[font=\scriptsize] at (1.35,-4.2) {each pair: \code{Z}, \code{Z}, \code{R}, \code{E}, \code{E}, \code{F}};
\end{tikzpicture}
\caption{Combining three goals. The second needs a renaming of type variables, and the third has a free variable $x$. The grey claims $c_i$ are where the proof file establishes the goals. In the last line $[g_1,g_2]$ and $[g_3]$ stand for the two statements above it.}
\label{fig:goaltree}
\end{figure}

Nothing in the appended part is trusted, and neither is the way the launcher finds the matching claims, which uses a hash of each statement. A wrong match would lead to an inference that the proved code rejects. What does matter is the task, and most of the design went into that.

\subsection{When do two files talk about the same thing?}
\label{app:goals-names}

The two files come from different sessions, so nothing in them lines up by position. \holtrace{} numbers types, terms and theorems in the order in which they appear: the type \id{real} is number 7 in one of our traces and number 12 in another. Only names connect the files, and a proof is free to use the name \code{+} for something other than addition. We settled on the principle that \emph{no name may mean two different things}. \Cref{tab:goalnames} lists the rules that follow from it.

\begin{table}[t]
\caption{What has to agree between the specification and the proof. ``Code'' means that the proved machine code enforces the rule, ``launcher'' that the launcher does.}
\label{tab:goalnames}
\centering\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{37mm}>{\raggedright\arraybackslash}p{74mm}>{\raggedright\arraybackslash}p{17mm}@{}}
\toprule
Item & Rule & Enforced by \\
\midrule
A goal & Proved without hypotheses. Bound variables may have other names, and type variables may be renamed one-to-one. Free variables keep their names. & code \\
\addlinespace[2pt]
Definitions the goal depends on, directly or not & The same defining equation, or the same type definition. & code \\
\addlinespace[2pt]
Symbols that occur only in the three axioms & The same definition if both files have one. The proof may leave them out. It may not be the only file that defines them, unless there are no goals. & code \\
\addlinespace[2pt]
Other constants and types defined in both files & The same definition. Otherwise an error, or a warning if the user asks for that. & launcher \\
\addlinespace[2pt]
Type variables that HOL Light generated & May differ between two copies of a definition by a one-to-one renaming. & launcher, then code \\
\addlinespace[2pt]
Labels of theorems & A label that the specification gives to a goal must not name a different statement in the proof. It may be missing. & launcher \\
\addlinespace[2pt]
Extra axioms in the proof & Rejected. & both \\
\bottomrule
\end{tabular}
\end{table}

The second row is what makes the check meaningful. As for Fermat, the launcher starts from the goals, follows every symbol to its definition in the specification, and puts these definitions into the task, so the proved code compares them. The other shared definitions cannot change what the goals say. The launcher compares them anyway, because a proof in which a familiar name has another meaning is more likely to be a mistake or a trick than something the reader wanted. The option \code{-{}-allow-unrelated-differences} turns these particular errors into warnings and leaves everything else in force.

\subsection{What real files changed}
\label{app:goals-lessons}

Two of these rules are second attempts, because the first versions rejected good proofs. A third lesson concerns the specification.

\subparagraph*{Generated type names.} When a definition leaves a type open, HOL Light invents a type variable, written as a question mark and a number that depends on the history of the session. The definition of \id{path_connected} uses \id{?1122993} in Bernstein's Fermat file and \id{?1123036} in ours. Compared literally, 59 constants shared by the two files would count as redefined (\gfile{benchmark/goals-types.txt}), although each pair is the same definition. The launcher now accepts a one-to-one renaming of generated names, and only of those, after comparing the two definitions in full. If the definition is one that the goals depend on, the launcher writes the \emph{specification's} equation with the proof's spelling into the task, and the proved code checks it exactly.

\subparagraph*{Pruned proofs.} Bernstein's pruner reduces the proof of \id{TRUTH} to eight claims, which mention none of the symbols in the axiom of infinity. An earlier version insisted on the definitions of those symbols whenever the specification had them, and so rejected a perfectly good proof. Now the proof may leave them out, and the launcher checks that it really does not declare them. The pruner can also keep a definition and drop the claim that states it, which the proved code needs. The launcher then names the constant and points to a script that prunes without this loss (\gfile{scripts/task-prune.py}).

\subparagraph*{Cheating too late.} \id{CHEAT_TAC} has to be the entire proof of a requested theorem. After other tactics it turns the current subgoal, without its assumptions, into the axiom, and the specification then asks for something else. The launcher warns if no labelled theorem in the specification matches a goal.

\subsection{What is proved, and what is now trusted}
\label{app:goals-trust}

The proved code is unchanged. The build links the same 26,621 bytes into \code{build/check} and compares them with the released ones. The main theorem holds for every task and every input, and so for the combined goal and the longer file. It only speaks about the final goal, however, and we want to know that each \emph{individual} goal is a theorem. We therefore proved in HOL Light that acceptance says something about every claim in the file (\glink{proof/goals.ml}{65}{HT_FULL_EVERY_CLAIM}):

\begin{lstlisting}
!policy bs ds h p lines k q.
  ht_full_check policy bs = SOME (ds,h,p) /\
  ht_read_lines bs = SOME lines /\
  ht_has_claim policy lines ht_full_initial (k,q)
  ==> ht_xproof policy ds k q /\ ...
\end{lstlisting}

\noindent In words: suppose the reference checker accepts the bytes \code{bs} with definitions \code{ds}, and some line of the file, read in the state that the preceding lines produce, claims $q$ under the hypotheses $k$. Then $q$ is derivable from $k$ in the theory of the whole file, using only the axioms allowed by \code{policy}. The omitted part says the same in the plain typed formulation of HOL used by the main theorem, and \glink{proof/typed_requirements.ml}{62}{HT_TASK_ACCEPT} supplies the first premise whenever the machine code accepts. The appended inferences contain a claim $\vdash g$ for every goal, so every goal is derivable. So is every other claim in the proof file, which is what makes a check with no goals worth running. Two small theorems confirm that the combined statement means what it should: \glink{proof/goals.ml}{80}{HT_GOAL_PAIR} says that the equation in step 4 is equivalent to $p\wedge q$, and \glink{proof/goals.ml}{91}{HT_GOAL_ABS} that the one in step 3 is equivalent to $\forall x.\,g$. A fresh replay of these proofs took 150 seconds (\gfile{benchmark/prove-goals.txt}).

What grows is the unverified launcher. The original has fewer than 400 lines of C, and this one adds about 1,500 lines of C++. An error in it cannot make the proved code accept a wrong inference. It could make the program answer the wrong question, by misreading a goal, omitting a required definition or overlooking a conflict among the others. Three things help to detect that.
\begin{itemize}
\item \code{-{}-show-task} prints exactly what the proved code receives: the combined goal, the three axioms and the required definitions.
\item \code{-{}-save-suffix} writes the appended inferences to a file, so that another checker can check the extended proof. Bernstein's \code{holtrace-verify} accepted all the extended proofs in \cref{tab:goalruns}.
\item For Fermat, the printed task is identical to the one that had been compared with the statement and the 26 definitions taken directly from HOL Light.
\end{itemize}
Verifying this part as well is future work.

\subsection{Experiments and controls}
\label{app:goals-runs}

\Cref{tab:goalruns} lists the recorded checks. In the first row the specification is Bernstein's trace of the Fermat proof, used only for its definitions, with a request for the final theorem added. The proof is our shortened certificate, which was exported and rewritten independently. The next two rows cut both files after the Multivariate theorem that every path-connected set is connected, and use each part in turn as the specification for the other. In the fourth row two separate sessions define the same new type and prove two facts about it, in the opposite order and with other names for the bound and type variables.

\begin{table}[t]
\caption{Two-file checks recorded in the repository (\gfile{benchmark/goals-names.json}, \gfile{benchmark/goal-pins.json}). Claims are those of the proof file, pins are the definitions that the proved code compared, and bytes is the size of the appended part. Times are single runs on the shared server, including reading and searching both files. A dash means that the run was not timed.}
\label{tab:goalruns}
\centering\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Requested & Proof & Claims & Goals & Pins & Bytes & Time \\
\midrule
Fermat's Last Theorem & shortened proof & 52,629,113 & 1 & 26 & 826 & 71.3\,s \\
path-connected $\Rightarrow$ connected & Bernstein's file, cut & 5,561,114 & 1 & 121 & 292 & -- \\
path-connected $\Rightarrow$ connected & our file, cut & 4,405,551 & 1 & 121 & 292 & -- \\
two facts about a new type & full session & 1,708,815 & 2 & 10 & 1,105 & 1.5\,s \\
$\forall n.\ n+0=n$ & full session & 1,708,717 & 1 & 20 & 309 & 1.3\,s \\
$\forall n.\ n+0=n$ & pruned proof & 107,135 & 1 & 20 & 307 & 0.4\,s \\
\id{T} & pruned \id{TRUTH} & 8 & 1 & 1 & 133 & -- \\
none & pruned \id{TRUTH} & 8 & 0 & 0 & 79 & -- \\
\bottomrule
\end{tabular}
\end{table}

The 71 seconds for Fermat should not be compared with the 30 seconds of \cref{sec:evaluation}. Here the launcher first reads and searches two files with 5.7\,GB between them, and the measurement is a single run. Its peak memory use was 13.5\,GiB.

The tests in \gfile{tests/goals.py} spend most of their effort on inputs that must fail. Among them are the following.
\begin{itemize}
\item \emph{The specification as its own proof.} Its requests are axioms that are not allowed.
\item \emph{A changed definition.} Two small files both prove \id{T} from a definition of \id{T}, but the definitions differ: one compares two copies of $\lambda p.\,p$, the other two copies of $\lambda p.\,p=p$. Each file is a correct proof on its own, and each is rejected against the other, even with the option that relaxes unrelated conflicts.
\item \emph{An error after the last goal.} A wrong inference at the end of the file causes rejection even if all the goals have been found by then.
\item \emph{A theorem with a hypothesis.} The trivial claim $g\vdash g$ does not count as a proof of $g$.
\item \emph{Near misses.} A missing goal, a wrong number of goals, a label attached to another statement, a type definition with its two conversion functions swapped, and a renaming that identifies two type variables are all rejected.
\end{itemize}

\subsection{Limits}
\label{app:goals-limits}

A match is up to the names of bound variables and type variables, and no further. A more general theorem in the proof does not count as a proof of a special case, and symbols must have the same names in both files. The limits of the checker in \cref{sec:limits}, such as one inference per claim, apply to the extended proof, and the launcher adds bounds of its own on the size of expanded terms. The proof must be a single file that starts from the three axioms. Bernstein also suggested a tool for merging traces, which we have not built.

\subsection{Repeating it}
\label{app:goals-repeat}

The small example needs a C++ compiler but no HOL Light:

\begin{lstlisting}
make goals-checker
build/check --expect 2 tests/goals.50 tests/truth.50
\end{lstlisting}

\noindent \code{make test-goals-checker} runs the controls. After \code{make setup}, which builds HOL Light, \gfile{scripts/task-example.sh} exports the examples from separate sessions, \gfile{benchmark/goals.py} and \gfile{benchmark/goal-pins.py} repeat the larger runs, and \code{make prove-goals} replays the additional theorems.

\end{document}